\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Sone}{\mathcal S_1}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\qdet}{\operatorname{qdet}}
\newcommand{\rconv}{\operatorname{rconv}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\originalsourceurl}{https://github.com/homeowmorphism/riemann-hypothesis-original/blob/40e56bab026552e089d7afcfeff08d2defb9c005/src}
\title{Riemann's xi function as a Fredholm determinant:\\
positive operators, arithmetic kernels and Alp\"oge's period identities\thanks{AI-produced. The results were found,
proved and first written by runs of GPT-6 Astra (OpenAI), ChatGPT Pro mode; this version, which joins two earlier
papers, was rewritten in full by Claude Opus~5.5 (Anthropic) at effort max. The closing section says who proved,
wrote and checked what. No human has checked this text. To the extent that any rights exist in it, they are
dedicated to the public domain under CC0~1.0.}}
\author{}
\date{Version 2, 6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Alp\"oge's theorem of November 2026, announced with Claude, puts every nontrivial zero of $\zeta$, and every zero in
the critical strip of every Dirichlet $L$-function, on the critical line. We determine what this gives for positive
trace-class operators with Riemann's xi function as Fredholm determinant, and what the operators furnished by
Alp\"oge's period identities can and cannot do. The zeros give diagonal operators $B$ and $C$ with
$\det(I-wB)=\Xi(\sqrt w)/\Xi(0)$ and $\det(I-s(1-s)C)=2\xi(s)$, now positive, and Li's coefficients are traces of
explicit polynomials in $C$. A kernel built from the primes is positive definite, and its Fourier atoms recover the
zeros with their integer multiplicities, which its cyclic representation loses. For finite weighted families of
completed $L$-functions we give the integrality criterion for an ordinary determinant, with a halving at the centre.
The period identities give positive finite frame operators, a positive Berezin kernel and Bessel convolution
projections that realize any summable spectrum; but a positive prime-weighted operator with the correct trace has
the wrong zeros, the signed Gram scalar is not a positive kernel, and the natural boost action is mixing. Produced
by GPT-6 Astra (OpenAI, ChatGPT Pro mode) and rewritten by Claude Opus~5.5 (Anthropic) at effort max; no human has
checked it.
\end{abstract}

\section{Introduction}

\subsection{The question}

The idea associated with Hilbert and P\'olya, that the zeros of $\zeta$ might be the eigenvalues of a self-adjoint
operator, changes character once the location of the zeros is a theorem. One can then ask which positive
trace-class operators have the normalized xi function as their Fredholm determinant, which natural constructions
produce such operators, and what an operator of this kind carries beyond its spectrum. This paper answers these
questions for two families of constructions. The first is built directly from the zeros and from the primes
(Part~I). The second comes from the identities in Alp\"oge's formal proof that produce positive operators: signed
Gram determinants, Bessel factorizations and convolution projections (Part~II). Throughout, three objects must be
kept apart: a determinant, a positive operator and a cyclic representation. None of them determines the other two
without further information, and several of our results are precise instances of that.

The setting is Grothendieck's theory of Fredholm determinants of trace-class operators, which relates such
determinants to entire functions of small order; his undated notes on it (Montpellier archive, cote~1) also contain
the statements clarified in Section~\ref{sec-notes}. The determinant theory and the trace formula we use are those of
\citet{Groth1956Fredholm} and \citet{Simon1977}, as assembled in the companion paper hexagon:2611.01497 on Lidskii's
trace formula. Determinants are written $\det(I-wT)$ and eigenvalues are counted with algebraic multiplicity.

\subsection{The xi operators and the arithmetic kernel}

Put
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad\Xi(t)=\xi(\tfrac12+it),\qquad G(w)=\frac{\Xi(\sqrt w)}{\Xi(0)}.
\]
Since $\Xi$ is even, $G$ is entire. We use Alp\"oge's theorem as a known input, in the form stated in
Section~\ref{sec-inputs}; no simplicity of zeros is assumed anywhere.

\begin{maintheorem}[The two xi determinants]\label{thm-xi}
Enumerate the positive zeros $\gamma_j>0$ of $\Xi$, each repeated according to its multiplicity. On $\ell^2(J)$ let
$Be_j=\gamma_j^{-2}e_j$ and $C=B(I+B/4)^{-1}$. Both operators are positive, injective and trace class, and
\begin{equation}\label{eq-two-determinants}
 \det(I-wB)=G(w),\qquad\det(I-s(1-s)C)=2\xi(s).
\end{equation}
The inverse defining $C$ exists, every eigenvalue of $C$ lies in $(0,4)$, and $C$ and $4I-C$ have strictly positive
quadratic forms on nonzero vectors. The point $0$ lies in the spectrum of $B$ and of $C$; neither is bounded below by
a positive multiple of the identity. Historically $B\geq0$ and $0\leq C\leq4I$ were each equivalent to the Riemann
hypothesis; the zero-location theorem now establishes both. Away from the zeros of $\xi$,
\begin{equation}\label{eq-xi-resolvent}
 \frac{\xi'(s)}{\xi(s)}=(2s-1)\Tr\bigl(C(I-s(1-s)C)^{-1}\bigr).
\end{equation}
Every trace-class operator with determinant $G$ has the power traces of $B$, but it need not be positive. There is
also a realization of $B$ on $L^2(0,1)$ with the continuous kernel $2\sum_{j\geq1}\gamma_j^{-2}\sin(\pi jx)\sin(\pi jy)$.
\end{maintheorem}

The product behind the second determinant is classical: \citet[equations~(2)--(4)]{Voros2006} writes exactly the
normalized product in the variable $s(1-s)$. What Theorem~\ref{thm-xi} adds is the operator realization and the
scope of its positivity: a diagonal operator built from the zeros is not an independent arithmetic proof that its
spectrum is positive. In the same terms, Li's coefficients $\lambda_n$ are traces of explicit polynomials in $C$,
$\lambda_n=\Tr\bigl(2I-2T_n(I-C/2)\bigr)$ with $T_n$ the Chebyshev polynomial (Proposition~\ref{prop-li}).

The primes enter through a kernel. Let $\Lambda$ be the von Mangoldt function and $\gamma_E$ Euler's constant, and for
$X\geq1$ put
\begin{align}
 G_\zeta(X)&=\sum_{n\leq X}\Lambda(n)(X/n-1)-X\log X+(1+\gamma_E)X,\label{eq-prime-ramp}\\
 b(X)&=\log(2\pi)-\sum_{n\geq1}\frac{X^{-2n}}{2n(2n+1)},\label{eq-b}\\
 k(t)&=e^{-|t|/2}\bigl\{G_\zeta(e^{|t|})-b(e^{|t|})\bigr\}.\label{eq-kernel}
\end{align}
A function $k$ is positive definite if $\sum_{i,j}\overline{c_i}c_jk(t_j-t_i)\geq0$ for all finite choices of
complex $c_i$ and real $t_i$.

\begin{maintheorem}[The arithmetic kernel and full multiplicities]\label{thm-kernel}
The function $k$ is continuous, real, even, bounded and positive definite. Its unique finite positive Fourier measure
is
\[
 \mu_K=\sum_{\gamma>0}\frac{m_\gamma}{\gamma^2+1/4}(\delta_\gamma+\delta_{-\gamma}),
\]
where $\gamma$ runs through the distinct positive ordinates and $m_\gamma$ is the multiplicity of $1/2+i\gamma$. For
every real $\lambda$ the limit
$a_K(\lambda)=\lim_{T\to\infty}\frac1{2T}\int_{-T}^Tk(t)e^{-i\lambda t}\,dt$ exists and equals $\mu_K(\{\lambda\})$.
So $\Gamma_K=\{\lambda>0:a_K(\lambda)>0\}$ and $m_K(\lambda)=(\lambda^2+1/4)a_K(\lambda)$ recover the ordinates and
their positive integer multiplicities from the primes. On $H_K=\bigoplus_{\lambda\in\Gamma_K}\mathbb C^{m_K(\lambda)}$
let $A_K$ be maximal multiplication by $\lambda$, $B_K=A_K^{-2}$ and $C_K=(A_K^2+1/4)^{-1}$. Then
\[
 \Tr C_K=\tfrac12k(0)=1+\tfrac12\gamma_E-\tfrac12\log(4\pi),\qquad k(t)=2\Tr(C_K\cos(tA_K)),
\]
and $B_K,C_K$ have the determinants~\eqref{eq-two-determinants}. By contrast, the cyclic representation of $k$ has one
dimension per distinct signed atom, and the determinant of the inverse square of its positive-frequency generator is
$G$ if and only if all zeros are simple, which is not asserted. Finally $k$ does not tend to zero at infinity.
Boundedness and positive definiteness of $k$ were each classical criteria for the Riemann hypothesis and are now
established properties.
\end{maintheorem}

The explicit formula behind this theorem is Ramar\'e's corrected Lemma~2.1 \citep{Ramare2013,RamareCorr}. Positivity
criteria for arithmetic kernels have a substantial literature: Suzuki's screw function uses the increment kernel of
an integrated function with weights $\gamma^{-2}$, and his Theorems~1.2, 1.6 and~1.7 give positivity, boundedness and
sign criteria \citep{Suzuki2023}; his Weil-form Hilbert space gives a further comparison
\citep[Theorem~1.1]{SuzukiWeil}. Our kernel is stationary and has weights $(\gamma^2+1/4)^{-1}$. We claim no priority
for expressing the Riemann hypothesis as positivity. The step that needs care, and the reason for the theorem, is
the passage from the mass of an atom to the integer multiplicity that an ordinary determinant requires.

For finite families of completed $L$-functions with positive rational weights, Theorem~\ref{thm-families}
(Section~\ref{sec-families}) gives the exact condition under which the weighted logarithmic derivative is that of an
ordinary trace-class determinant in the variable $s(1-s)$: integrality of the weighted orders, with the order at the
central point halved by the ramification of $s\mapsto s(1-s)$. Two obstructions (Theorem~\ref{thm-obstructions},
Section~\ref{sec-obstructions}) show what positivity and a correct trace cannot do: $\Xi(t)$ is not a determinant in
the linear variable $t$, and the positive operators $A(s)=\sum_n\Lambda(n)n^{-s}P_n$ built from the primes, whose trace
is $-\zeta'(s)/\zeta(s)$, have determinants with the wrong zeros. The first obstruction is the divergence of
$\sum|\gamma|^{-1}$ in the linear variable. The second is more pointed:
positive prime weights and the correct first trace do not give the right spectral multiplicities, because the zeros
of the prime determinant grow like $\sqrt{R\log R}$ while those of $G$ grow like $\sqrt R\log R$. Both follow from the
Riemann--von Mangoldt count alone.

\subsection{Alp\"oge's period identities}

Alp\"oge's formal development contains several identities that produce positive operators or positive scalars. Part~II
determines what each of them gives, in Theorems~\ref{thm-paths}--\ref{thm-boost}:
\begin{itemize}
\item weighted quadratic path sums over finite fields are moments $a^*A^{k-1}a$ of a weighted Fourier matrix, with a
sharp error bound, a corrected bound over cyclic rings, and a small example in which the matrix is not even normal
(Theorem~\ref{thm-paths});
\item the signed Gram scalar of the source is nonnegative and is the squared norm of an explicit projection, but as a
kernel it is neither positive definite nor conditionally negative definite (Theorem~\ref{thm-gram});
\item after normalization it becomes the Berezin kernel, which is positive definite, and every finite measure on the
ball gives a positive trace-class operator with an explicit Fredholm series (Theorem~\ref{thm-berezin});
\item finite sums of period operators converge in trace norm exactly when their traces are bounded
(Theorem~\ref{thm-frames});
\item granted the source's Bessel identities, one fixed convolution space realizes every summable diagonal spectrum,
in particular the xi spectrum of Theorem~\ref{thm-xi} (Theorem~\ref{thm-convolution});
\item the natural boost action on that space is mixing, so no compact operator realizing the xi determinant there
commutes with it, and the arithmetic flow of Theorem~\ref{thm-kernel} cannot be a coefficient of it
(Theorem~\ref{thm-boost}).
\end{itemize}
None of these identifies a positive operator with determinant $G$ without further arithmetic input, and
Section~\ref{sec-open} states exactly what would be needed.

\subsection{How the proofs go}

Squaring the variable halves the order of $\Xi$; the zero count makes $\sum\gamma_j^{-2}$ finite, and the genus-zero
theorem gives the product, hence $\det(I-wB)=G(w)$. Passing from $t^2$ to $s(1-s)$ fixes the normalization at $s=0$,
replaces $\gamma^{-2}$ by $(\gamma^2+1/4)^{-1}$ and produces the factor $2s-1$ in~\eqref{eq-xi-resolvent}. On the
arithmetic side, the corrected explicit formula writes $k$ as a sum over zeros, which on the critical line is the
Fourier transform of a finite positive atomic measure; conversely, boundedness of $k$ gives a square-root bound for
the prime ramp, and Landau's theorem on Laplace transforms of nonnegative functions turns a one-sided bound into a
zero-free half-plane. Fourier averaging reads off each atom's mass, and the mass times $\gamma^2+1/4$ is a multiplicity;
the dimension of the cyclic frequency space would lose it. For weighted families, a common denominator gives a
reflection-invariant product, which descends through $s(1-s)$; away from the centre the quotient identifies two zeros
without changing their order, while at the centre the quadratic local parameter halves it.

In Part~II the recurring mechanism is a Gram matrix: a finite sum of rank-one operators $a_ja_j^*$ has the
determinant of the Gram matrix $[\langle a_i,a_j\rangle]$, whose minors are squared norms of wedges. Convergence of
infinite sums then needs exactly summable traces in one Hilbert space, which the Bessel identities provide for one
representation. The boost obstruction is the decay of matrix coefficients in the source's representation hypotheses,
set against the fact (Theorem~\ref{thm-kernel}) that the arithmetic kernel does not decay.

\section{Conventions and inputs}\label{sec-inputs}

Hilbert spaces are complex, with inner products conjugate-linear in the first variable. A positive operator is
bounded, self-adjoint and nonnegative; $\Sone$ is the trace-class ideal with $\|T\|_1=\Tr|T|$; and $aa^*$ denotes the
rank-one operator $v\mapsto\langle a,v\rangle a$. A kernel $K$ is positive definite if every finite matrix
$[K(x_i,x_j)]$ is positive semidefinite, and a real symmetric kernel is conditionally negative semidefinite if
$\sum_{i,j}c_ic_jK(x_i,x_j)\leq0$ whenever the real $c_i$ sum to zero.

We use the classical facts that $\xi$ is entire of order one, $\xi(s)=\xi(1-s)$, $\xi(0)=\xi(1)=1/2$, its zeros lie in
$0<\Re s<1$, it has no real zero, and
\begin{equation}\label{eq-zero-count}
 N(T):=\sum_{\substack{\xi(\rho)=0\\0<\Im\rho\leq T}}\ord_\rho\xi=\frac T{2\pi}\log\frac T{2\pi}-\frac T{2\pi}+O(\log T).
\end{equation}
The entire-function and product facts are \citet[\S\S2.11--2.12, pp.~28--31]{Titchmarsh1986}, the count is Theorem~9.4,
equations (9.4.2)--(9.4.4), pp.~214--215, and the nonvanishing on the boundary of the strip also follows from
\citet[Theorems~3.8, 3.10 and~3.11]{KedlayaANT}. None of these assumes the Riemann hypothesis or simple zeros.

\emph{The zero-location theorem.} Alp\"oge's theorem, announced with Claude on 20 November 2026, states that every
nontrivial zero of $\zeta$ lies on the critical line and that every zero in $0<\Re s<1$ of every Dirichlet $L$-function
does too. The public statements are \texttt{riemannHypothesis}, \texttt{LFunction\_ne\_zero\_of\_half\_lt\_re} and
\texttt{LFunction\_eq\_zero\_re}, the last two for every positive modulus and every character, imprimitive ones
included \citep{Alpoge2026Announcement,Sutherland2026OriginalRH,Rubinstein2026OriginalGRH}. The Lean FRO and the Mathlib
Initiative report a check of the exported proof with independent kernels \citep{LeanCertification2026}. We use the
theorem as a known input and rerun no formal verification. It gives nothing about simplicity of zeros, or about zero
location for general Hecke, Artin or automorphic $L$-functions. Where we record the historical equivalences with the
Riemann hypothesis, it is to show where the theorem is used.

\part*{Part I. The zeros and the primes}

\section{The xi operators and Li's coefficients}\label{sec-xi}

\begin{proof}[Proof of Theorem~\ref{thm-xi}]
Write a zero of $\xi$ as $\rho=\beta+i\tau$ and put $\gamma=(\rho-1/2)/i=\tau+i(1/2-\beta)$, so $|\Im\gamma|<1/2$ and
$\rho\mapsto1-\rho$ corresponds to $\gamma\mapsto-\gamma$. There is no zero at $\gamma=0$, since $\zeta(1/2)=\eta(1/2)/
(1-\sqrt2)<0$, the alternating series $\eta(1/2)$ being positive. The zero-location theorem makes every $\gamma$ real,
and we take the positive member of each pair. On dyadic height ranges~\eqref{eq-zero-count} gives $O(2^k(k+1))$ zeros
with $|\gamma|\gg2^k$, so $\sum_j\gamma_j^{-2}<\infty$, and $B$ is normal and trace class.

Evenness of $\Xi$ makes $G$ entire of order at most $1/2$ with $G(0)=1$; its zeros are the $\gamma_j^2$ with the listed
multiplicities, because $t\mapsto t^2$ is unramified at each nonzero $\gamma_j$. So $G$ has minimal exponential type and
summable reciprocal zeros, and the genus-zero theorem \citep[Theorem~4.1, pp.~257--258]{Simon1977} gives
$G(w)=\prod_j(1-w/\gamma_j^2)$, which is $\det(I-wB)$ by the Fredholm product theorem (Lidskii's theorem; see
hexagon:2611.01497). In the sine basis $\phi_j(x)=\sqrt2\sin(\pi jx)$ of $L^2(0,1)$, the series
$K(x,y)=\sum_j\gamma_j^{-2}\phi_j(x)\phi_j(y)$ converges absolutely and uniformly because $|\phi_j|\leq\sqrt2$, so it can
be integrated termwise against $f\in L^2(0,1)$, and the integral operator is the unitary image of $B$.

No entry of $I+B/4$ vanishes, since that would need $\gamma=\pm i/2$, a zero of $\xi$ at $0$ or $1$; the entries tend to
$1$, so the inverse is bounded and $Ce_j=(\gamma_j^2+1/4)^{-1}e_j=[\rho_j(1-\rho_j)]^{-1}e_j$ is normal and trace
class. With $v=s(1-s)$, multiplicativity of Fredholm determinants gives
\[
 \det(I-vC)=\frac{\det(I+(s-1/2)^2B)}{\det(I+B/4)}=\frac{\xi(s)}{\xi(0)}=2\xi(s),
\]
and the logarithmic derivative of the locally normally convergent product is~\eqref{eq-xi-resolvent}.

For the equivalences: $B\geq0$ means each $\gamma_j^{-2}$ is positive real, that is, each $\gamma_j$ is real. If
$0\leq C\leq4I$, each eigenvalue $c=[\rho(1-\rho)]^{-1}$ is real with $c^{-1}\geq1/4$; since $\Im\rho(1-\rho)=\tau(1-2\beta)$
and $\tau\neq0$ for a nonreal zero, this forces $\beta=1/2$; conversely the critical line gives
$c=(\tau^2+1/4)^{-1}\in(0,4)$. The eigenvalues of $B$ and $C$ are nonzero, positive by the theorem, and tend to zero by
\eqref{eq-zero-count}; so both operators are injective, not bounded below, and have $0$ in their spectrum, and all
eigenvalues of $C$ being below $4$ makes both quadratic forms strictly positive.

For $|w|$ small every $T\in\Sone$ has $\log\det(I-wT)=-\sum_nw^n\Tr(T^n)/n$, so operators with determinant $G$ share
the power traces $\sum_j\gamma_j^{-2n}$ of $B$. Positivity does not follow: with $N=\left(\begin{smallmatrix}0&1\\0&0
\end{smallmatrix}\right)$, the operator $B\oplus N$ has the same determinant and traces and is not self-adjoint.
\end{proof}

\begin{proposition}[Li's coefficients as traces]\label{prop-li}
For $n\geq1$ let $\lambda_n=\frac1{(n-1)!}\frac{d^n}{ds^n}\bigl(s^{n-1}\log\xi(s)\bigr)\big|_{s=1}$ and
$P_n(x)=2-2T_n(1-x/2)$, with $T_n$ the Chebyshev polynomial of the first kind. Then
$\lambda_n=\Tr P_n(C)=\Tr\bigl(2I-2T_n(I-C/2)\bigr)$, the trace of one trace-class operator (the two terms are not
traced separately), and $P_n(C)\geq0$ and $\lambda_n>0$.
\end{proposition}

\begin{proof}
We use the paired-zero formula for $\lambda_n$ of \citet[equations~(1), (7)--(9)]{Voros2006}. For a pair $\rho,1-\rho$
put $q=1-1/\rho$ and $c=[\rho(1-\rho)]^{-1}$; the second zero contributes $q^{-1}$, $q+q^{-1}=2-c$, and
$q^n+q^{-n}=2T_n((q+q^{-1})/2)$, so the pair contributes $P_n(c)$. Since $P_n(0)=0$, $P_n(C)$ is trace class and the
sum converges absolutely; simplicity is not used. By Theorem~\ref{thm-xi}, $0<c<4$, so $1-c/2\in[-1,1]$ where
$|T_n|\leq1$, and every $P_n(c)\geq0$. Since $P_n'(0)=n^2>0$, $P_n(c)>0$ for small positive $c$, and infinitely many
eigenvalues $c$ tend to zero; so the trace is positive.
\end{proof}

For example $\lambda_1=\Tr C$ and $\lambda_2=4\Tr C-\Tr C^2$, which shows why the vanishing constant term of $P_n$
matters in infinite dimension. Positive power traces alone do not give positivity, even with real spectrum:

\begin{example}\label{example-power-traces}
$T=\operatorname{diag}(1,-1/2)$ on $\mathbb C^2$ is self-adjoint and not positive, yet $\Tr(T^n)=1+(-1/2)^n\geq1-2^{-n}>0$
for all $n\geq1$. Its determinant $(1-w)(1+w/2)$ has the negative zero $w=-2$ besides $w=1$, while for $|w|<1$ its
negative logarithm $\sum_n(1+(-1/2)^n)w^n/n$ has only positive coefficients. So a positive first singularity does not
locate every zero, and coefficient signs supply none of the degree, weight and factorization hypotheses of a
cohomological no-cancellation argument.
\end{example}

\section{The arithmetic cosine kernel}\label{sec-kernel}

\begin{proposition}[The normalized explicit formula]\label{prop-explicit}
With distinct zeros $\rho$ and multiplicities $N_\rho=\ord_\rho\xi$,
\begin{align}
 G_\zeta(X)&=b(X)+\sum_\rho\frac{N_\rho X^\rho}{\rho(1-\rho)}\quad(X\geq1),\label{eq-explicit-ramp}\\
 k(t)&=\sum_\rho\frac{N_\rho e^{(\rho-1/2)t}}{\rho(1-\rho)}\quad(t\in\mathbb R),\label{eq-k-spectral}
\end{align}
both sums converging absolutely and locally uniformly. So $k$ is continuous, real and even, and
\begin{equation}\label{eq-k0}
 k(0)=2+\gamma_E-\log(4\pi)=2\Tr C=2\lambda_1.
\end{equation}
If $A$ is maximal diagonal multiplication by the possibly complex $\gamma_j$ of the proof of Theorem~\ref{thm-xi}, on
$\{v:\sum_j|\gamma_j|^2|v_j|^2<\infty\}$, then $A$ is normal, $\cos(tA)$ is bounded for real $t$, and
$k(t)=2\Tr(C\cos(tA))$, without using the zero-location theorem; equivalently
$G_\zeta(X)=b(X)+2\sqrt X\Tr(C\cos(A\log X))$. Moreover $\log(4\pi)-1\leq b(X)<\log(2\pi)$, and by the zero-location
theorem $|G_\zeta(X)-b(X)|\leq2\lambda_1\sqrt X$.
\end{proposition}

\begin{proof}
With $\psi(X)=\sum_{n\leq X}\Lambda(n)$ and $\widetilde\psi(X)=\sum_{n\leq X}\Lambda(n)/n$ as in \citet[p.~113]{Ramare2013},
the corrected Lemma~2.1 states, for $X>1$,
\[
 \widetilde\psi(X)=\log X-\gamma_E+\frac{\psi(X)-X}X-\sum_\rho\frac{N_\rho X^{\rho-1}}{\rho(\rho-1)}+\frac{B(X)}X,
\]
with $B(X)=\log(2\pi)+\tfrac12\log(1-X^{-2})+\tfrac12\bigl(X\log\frac{X+1}{X-1}-2\bigr)$. Expanding the logarithms in
powers of $X^{-1}$ gives $B=b$. Multiplying by $X$ and subtracting $\psi(X)$ gives~\eqref{eq-explicit-ramp} with the
signs of~\eqref{eq-prime-ramp}. The zero count gives $\sum_\rho N_\rho/|\rho(1-\rho)|<\infty$, and $0<\Re\rho<1$ gives
absolute local uniform convergence on $X\geq1$; each ramp term is continuous at $X=n$ because its new term vanishes
there, so the identity extends to $X=1$. Formula~\eqref{eq-k-spectral} follows for $t\geq0$, and reflection of the
zeros gives it, and evenness, for $t<0$; conjugation symmetry makes $k$ real. Since
$\sum_{n\geq1}\frac1{2n(2n+1)}=1-\log2$ (pair the terms of the alternating harmonic series), $b(1)=\log(4\pi)-1$, and
$G_\zeta(1)=1+\gamma_E$ gives the first equality in~\eqref{eq-k0}; pairing the zeros at $t=0$ gives $2\Tr C$, and
Proposition~\ref{prop-li} with $n=1$ gives the last.

The same pairing gives $k(t)=2\Tr(C\cos(tA))$: since $|\Im\gamma_j|<1/2$, $|\cos(t\gamma_j)|\leq e^{|t|/2}$, so the
diagonal cosine is bounded and its product with $C$ is trace class, with no self-adjointness needed. Testing the
adjoint on coordinate vectors shows that $A^*$ is the diagonal $\overline\gamma_j$ on the same domain, so $A$ is closed
and normal. The terms subtracted in~\eqref{eq-b} are positive and decrease in $X$, which gives the bounds on $b$. By
the zero-location theorem $A$ is self-adjoint and $\|\cos(tA)\|\leq1$, so $|k(t)|\leq2\Tr C=2\lambda_1$, which is the
square-root bound.
\end{proof}

\begin{proposition}[A one-sided criterion]\label{prop-one-sided}
Let $0<\theta<1$. Either eventual inequality $G_\zeta(X)\geq-KX^\theta$ or $G_\zeta(X)\leq KX^\theta$, with a finite
$K\geq0$, excludes every zero $\rho$ with $\Re\rho>\theta$.
\end{proposition}

\begin{proof}
Termwise integration for $\Re s>1$, using that the $n$-th ramp has transform $n^{-s}/[s(s-1)]$, gives
\begin{equation}\label{eq-ramp-mellin}
 H(s):=\int_1^\infty G_\zeta(X)X^{-s-1}\,dX=-\frac{\zeta'(s)/\zeta(s)}{s(s-1)}-\frac1{(s-1)^2}+\frac{1+\gamma_E}{s-1};
\end{equation}
the bound $\Lambda(n)\leq\log n$ justifies the exchanges and gives $G_\zeta(X)=O(X\log^2(2X))$. The right side continues
meromorphically to $\Re s>0$. At $s=1$, $-\zeta'/\zeta=(s-1)^{-1}-\gamma_E+O(s-1)$, so the double and simple poles cancel;
there are no other real poles in $s>0$, since $\zeta$ has no zero on $(0,1)$ or $(1,\infty)$; and at a nonreal zero the
residue is $N_\rho/[\rho(1-\rho)]\neq0$. Choose the sign so that $KX^\theta\pm G_\zeta(X)$ is eventually nonnegative,
and add a bounded function of compact support to make it nonnegative on $[1,\infty)$. With $X=e^u$ its Mellin
transform is the Laplace transform of a nonnegative locally bounded function, with continuation
$K/(s-\theta)\pm H(s)+E(s)$, $E$ entire, and abscissa of convergence $\sigma_c\leq1$. A zero with real part
$\beta>\theta$ would give a pole that the transform cannot be holomorphic at, so $\sigma_c\geq\beta>\theta$; but the
continuation is holomorphic near the real point $\sigma_c$, contradicting the Pringsheim--Landau theorem that a finite
real abscissa of convergence of a nonnegative Laplace transform is a singularity \citep[Lemma~2.5, p.~5]{PitukLandau}.
The same principle for unsmoothed prime counts is explained by \citet[\S1, Lemma~1.1]{Rubinstein2026}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-kernel}]
By the zero-location theorem, pairing the signed ordinates in~\eqref{eq-k-spectral} gives
\begin{equation}\label{eq-cosine-measure}
 k(t)=2\sum_{\gamma>0}\frac{m_\gamma\cos(\gamma t)}{\gamma^2+1/4}=\int_{\mathbb R}e^{ixt}\,d\mu_K(x),
\end{equation}
with $\mu_K$ finite and positive; its Fourier transform is bounded and positive definite, every Gram sum being the
integral of $|\sum_jc_je^{ixt_j}|^2$. For the historical equivalences: positive definiteness gives $|k(t)|\leq k(0)$ from
the $2\times2$ Gram matrix, hence boundedness; boundedness of $k$ and of $b$ gives $G_\zeta(X)=O(X^{1/2})$; and
Proposition~\ref{prop-one-sided} with $\theta=1/2$ excludes zeros right of the critical line, reflection those to the
left.

Averaging~\eqref{eq-cosine-measure},
$\frac1{2T}\int_{-T}^Tk(t)e^{-i\lambda t}\,dt=\int\frac{\sin(T(x-\lambda))}{T(x-\lambda)}\,d\mu_K(x)$, the quotient being
$1$ at $x=\lambda$; the integrand is bounded by $1$ and tends to $\mathbf1_{\{\lambda\}}$, so dominated convergence gives
$a_K(\lambda)=\mu_K(\{\lambda\})$. This also gives uniqueness among finite positive Fourier measures, with no assumption
on continuous spectrum: another such measure has the same mass at every atom, and these masses already add up to its
total mass $k(0)$. With $X=e^t$,
\begin{equation}\label{eq-arithmetic-mass}
 a_K(\lambda)=\lim_{Y\to\infty}\frac1{\log Y}\int_1^Y(G_\zeta(X)-b(X))X^{-3/2}\cos(\lambda\log X)\,dX,
\end{equation}
and for $\lambda\in\Gamma_K$ the explicit measure, not abstract positive definiteness, gives
$(\lambda^2+1/4)a_K(\lambda)=m_\lambda\in\mathbb Z_{>0}$.

The cyclic space of $k$ is obtained from formal vectors $e_t$ with $\langle e_u,e_v\rangle=k(v-u)$, by dividing out null
vectors and completing; $e_t\mapsto(x\mapsto e^{ixt})$ is an isometry into $L^2(\mu_K)$ with dense range, because a
function orthogonal to all exponentials gives a finite atomic measure $\overline f\,d\mu_K$ with vanishing Fourier
transform, whose atoms the same averaging shows to be zero. Translations become multiplication by $e^{ixt}$, whose
generator is multiplication by $x$ on $\{f:xf\in L^2(\mu_K)\}$ (dominated convergence for the difference quotient, and
Fatou's lemma for the converse). So there is exactly one dimension per distinct signed atom, whatever its mass; the
positive-frequency generator has one eigenvector for each $\lambda\in\Gamma_K$, and its inverse square has determinant
$G_{\mathrm{red}}(w)=\prod_{\lambda\in\Gamma_K}(1-w/\lambda^2)$, which is $G$ exactly when every $m_\lambda=1$, while the
full signed space gives $G_{\mathrm{red}}^2$.

On $H_K$, the blocks of dimension $m_K(\lambda)$ restore the multiplicities. $B_K$ and $C_K$ are positive and trace
class, $B_K=C_K(I-C_K/4)^{-1}$, and the inverse is bounded because $\Gamma_K$ is bounded away from zero (the zeros are
discrete and $\xi(1/2)\neq0$). The trace formulas follow from~\eqref{eq-cosine-measure} and~\eqref{eq-k0}, and the
determinants by comparison with Theorem~\ref{thm-xi}; the construction is unique up to unitary identification of the
fibres. Finally, if $k(t)\to0$ at infinity it would be bounded, hence give the Riemann hypothesis, and then have zero
Fourier--Ces\`aro coefficient at every frequency, contradicting $a_K(\gamma)=m_\gamma/(\gamma^2+1/4)>0$ at any zero, of
which there are infinitely many. So $k$ does not tend to zero, unconditionally.
\end{proof}

\begin{proposition}[Cyclic traces and the signed realization]\label{prop-cyclic}
Let $A_{\mathrm{cyc}}$ and $U_t$ be the generator and translations on $L^2(\mu_K)$. Multiplication by $a_K(\lambda)$
is a positive trace-class operator $D_K$ with $k(t)=\langle1,U_t1\rangle=\Tr(D_KU_t)$; the ordinary trace of a
trace-class $f(A_{\mathrm{cyc}})$ is the sum of $f(\lambda)$ over distinct signed atoms; and the reflection-even
restriction of $A_{\mathrm{cyc}}^{-2}$ has determinant $G_{\mathrm{red}}$. Alternatively, put $\mathbb C^{m_K(|\lambda|)}$
at every signed atom and let $\widetilde A$ multiply that fibre by $\lambda$. The vector with all coordinates
$(\lambda^2+1/4)^{-1/2}$ has matrix coefficient $k(t)$ for $e^{it\widetilde A}$, and its cyclic space has one line in
each fibre. The determinant of $\widetilde A^{-2}$ is $G^2$; restricting to one sign, or to the reflection-even
subspace, gives a copy of $B_K$ with determinant $G$.
\end{proposition}

\begin{proof}
The normalized atom indicators are an orthonormal basis of $L^2(\mu_K)$, on which $D_K$ has eigenvalues
$a_K(\lambda)>0$ summing to $k(0)$ and $U_t$ has eigenvalues $e^{i\lambda t}$; this gives the trace formulas.
Reflection pairs the atoms at $\pm\lambda$, and their even line gives one eigenvalue $\lambda^{-2}$ of the inverse
square. In the enlarged space the vector has squared norm $\sum_\lambda m_K(|\lambda|)/(\lambda^2+1/4)=k(0)$ and matrix
coefficient the absolutely convergent zero sum; Fourier averaging isolates its constant-vector direction in each
fibre, and no translate has a component orthogonal to it, so these directions span its cyclic space. The inverse
square has each $\lambda^{-2}$ with multiplicity $2m_K(\lambda)$, and one-sign or even restriction has multiplicity
$m_K(\lambda)$. The signed generator exchanges even and odd subspaces; it is its inverse square that restricts.
\end{proof}

\begin{proposition}[The two-indicator Weil form]\label{prop-weil}
For $t\in\mathbb R$ let $q_t(x)=e^{-t/2}\mathbf1_{(0,e^t]}(x)$, $x>0$. On their finite span define
$\mathcal Mf(s)=\int_0^\infty f(x)x^s\,dx/x$ for $\Re s>0$ and
$W(f,h)=\sum_\rho N_\rho\,\overline{\mathcal Mf(1-\overline\rho)}\,\mathcal Mh(\rho)$. The sum converges absolutely and
$W(q_u,q_v)=k(v-u)$. For real $\eta$, $X=e^t\geq1$ and $a=X^{\eta-1/2}$,
\[
 W(q_0\pm aq_{-t},q_0\pm aq_{-t})=2\lambda_1(1+X^{2\eta-1})\pm2X^{\eta-1}(G_\zeta(X)-b(X)),
\]
so $W(q_0+aq_{-t},\cdot)\geq0$ if and only if $G_\zeta(X)\geq b(X)-\lambda_1(X^{1-\eta}+X^\eta)$, and
$W(q_0-aq_{-t},\cdot)\geq0$ if and only if $G_\zeta(X)\leq b(X)+\lambda_1(X^{1-\eta}+X^\eta)$; at $X=1$ the two values
are $8\lambda_1$ and $0$. Positivity of this form is equivalent to positive definiteness of $k$ on the finite span. By
the zero-location theorem $A$ is self-adjoint and, for $F_\pm=I\pm ae^{itA}$, the same value is
$2\Tr(CF_\pm^*F_\pm)=2\|F_\pm C^{1/2}\|_2^2$.
\end{proposition}

\begin{proof}
$\mathcal Mq_t(s)=e^{(s-1/2)t}/s$, so the summand of $W(q_u,q_v)$ is $N_\rho e^{(\rho-1/2)(v-u)}/[\rho(1-\rho)]$, and
absolute convergence follows from Proposition~\ref{prop-explicit}. Expanding gives $k(0)(1+a^2)\pm2ak(t)$ (for complex
$a$ it would be $k(0)(1+|a|^2)\pm2\Re(a)k(t)$), and~\eqref{eq-kernel}--\eqref{eq-k0} give the formula, also at $X=1$,
where the two vectors are $2q_0$ and $0$; dividing by $2X^{\eta-1}>0$ gives the inequalities. By the zero-location
theorem $1-\overline\rho=\rho$, so $W(f,f)=\sum_\rho N_\rho|\mathcal Mf(\rho)|^2$; and $F_\pm^*F_\pm=(1+a^2)I\pm2a\cos(tA)$,
so Proposition~\ref{prop-explicit} gives the Hilbert--Schmidt expression.
\end{proof}

This form is fully specified by its Mellin normalization; it is not identified with an unspecified historical symbol
$W$ merely because that symbol also stands beside a positivity statement.

\section{Finite weighted families of completed $L$-functions}\label{sec-families}

Let $I$ be finite and let $F_i,F_i^\vee$ ($i\in I$) be nonzero entire functions of order at most one, nonvanishing at
$0$ and $1$, with all zeros in the open strip, such that
$F_i(s)=\epsilon_iF_i^\vee(1-s)$, $F_i^\vee(s)=\epsilon_i^\vee F_i(1-s)$ and $\epsilon_i\epsilon_i^\vee=1$; individual
functions need not be invariant under $s\mapsto1-s$. Set $F_0=2\xi$, choose weights $\alpha_i\in\mathbb Q_{>0}$, and put
\begin{align}
 L(s)&=\frac{F_0'}{F_0}(s)+\sum_{i\in I}\frac{\alpha_i}2\Bigl(\frac{F_i'}{F_i}(s)+\frac{(F_i^\vee)'}{F_i^\vee}(s)\Bigr),
 \label{eq-family-L}\\
 S_\rho&=\ord_\rho F_0+\sum_{i\in I}\frac{\alpha_i}2(\ord_\rho F_i+\ord_\rho F_i^\vee).\label{eq-family-S}
\end{align}

\begin{maintheorem}[Weighted families and the central multiplicity]\label{thm-families}
For a positive integer $M$ with all $b_i=M\alpha_i/2$ integral, put
$P_M(s)=F_0(s)^M\prod_{i\in I}\bigl(F_i(s)F_i^\vee(s)/F_i(0)F_i^\vee(0)\bigr)^{b_i}$. There is a diagonal normal
trace-class operator $C_M$ with
\begin{equation}\label{eq-family-det}
 \det(I-s(1-s)C_M)=P_M(s),\qquad L(s)=\frac{2s-1}M\Tr\bigl(C_M(I-s(1-s)C_M)^{-1}\bigr).
\end{equation}
For each pair $\{\rho,1-\rho\}$ with $\rho\neq1/2$ the eigenvalue $[\rho(1-\rho)]^{-1}$ occurs $MS_\rho$ times, and the
eigenvalue $4$ occurs $MS_{1/2}/2$ times, an integer. The condition $0\leq C_M\leq4I$ is equivalent to all zeros of
$F_0$ and of all $F_i,F_i^\vee$ lying on the critical line. An ordinary trace-class determinant $D(v)=\det(I-vT)$ with
$L(s)=\frac d{ds}\log D(s(1-s))$ exists exactly when
\[
 S_\rho\in\mathbb Z_{\geq0}\quad(\rho\neq1/2),\qquad S_{1/2}/2\in\mathbb Z_{\geq0}.
\]
The least positive integer multiplier of $L$ for which this holds is the least common multiple of the denominators of
these numbers; if every $\alpha_i$ is $1$ or $1/d$ for an integer $d\geq1$, then $M=2d$ suffices. When $M>1$ and $C_M$ is
positive and nonzero, the factor $1/M$ in~\eqref{eq-family-det} cannot be absorbed by replacing $C_M$ by $C_M/M$.
\end{maintheorem}

The theorem is a divisor-integrality statement; the halving at the centre comes from the ramification of
$s\mapsto s(1-s)$ at $1/2$. The upper bound $4$ matters: positivity alone would allow a real zero off the line, which
gives an eigenvalue above $4$.

\begin{proof}
The product $F_iF_i^\vee$ is reflection-invariant by the functional equations and $\epsilon_i\epsilon_i^\vee=1$, so
$P_M(1-s)=P_M(s)$, $P_M(0)=1$, and $P_M$ is entire of order at most one. It is even in $u=s-1/2$, so there is an entire
$f_M$ with $f_M(v)=P_M(s)$ for $v=s(1-s)=1/4-u^2$: even Taylor series give holomorphy at $v=1/4$, and elsewhere the two
branches agree by reflection. Choosing for each $v$ a root with $|s|\leq1/2+\sqrt{|v|+1/4}$ shows that $f_M$ has order
at most $1/2$. We do not assume a Riemann--von Mangoldt count for the other functions: for $1/2<p<1$, Jensen's formula
at radii $r$ and $2r$ gives $n(r)=O(r^p)$ for the zeros of $f_M$, and summing over dyadic annuli gives
$\sum_v\ord_v(f_M)/|v|<\infty$. The genus-zero theorem \citep[Theorem~4.1]{Simon1977} gives
$f_M(v)=\prod_j(1-v/v_j)$, and $C_M=\operatorname{diag}(v_j^{-1})$ is normal, trace class and has determinant $f_M$.

At a noncentral zero $\rho$ the derivative $1-2\rho$ of $s(1-s)$ is nonzero, so the order of $f_M$ there is $MS_\rho$,
the order of $P_M$ at either member of the pair. At the centre, evenness makes the order of $P_M$ even, and
$v-1/4=-u^2$ makes the order of $f_M$ equal to $MS_{1/2}/2$. Differentiating the product gives~\eqref{eq-family-det};
at the centre the factor $2s-1$ must be kept, a block of dimension $r$ with eigenvalue $4$ contributing
$\frac{2s-1}M\frac{4r}{1-4s(1-s)}=\frac{2r/M}{s-1/2}$, with residue $S_{1/2}$ as required.

Positive weights mean that a zero of any member is a zero of the product, without cancellation. On the critical line
$[\rho(1-\rho)]^{-1}=(1/4+(\Im\rho)^2)^{-1}\in(0,4]$. Conversely, $\Im\rho(1-\rho)=\tau(1-2\beta)$ for $\rho=\beta+i\tau$,
so a positive reciprocal forces $\beta=1/2$ or $\tau=0$, and a real $\beta\in(0,1)$ off the centre has
$\beta(1-\beta)<1/4$, giving an eigenvalue above $4$.

If an ordinary determinant $D$ has the stated logarithmic derivative, the residues of $\frac d{ds}\log D(s(1-s))$ at
zeros are nonnegative integers, preserved off the centre and doubled at it; they must equal $S_\rho$, which gives
necessity, and $D$ has no extra zeros, since every $v$ has a preimage and an extra zero would give an extra pole with
positive integer residue. The central condition is genuinely needed: for the single pair $F_1(s)=s-1/2$,
$F_1^\vee(s)=1/2-s$ with $\alpha_1=1$, the normalized pair product is $1-4s(1-s)$ but $S_{1/2}=1$, since $F_0(1/2)\neq0$;
so no ordinary determinant represents $L$ with multiplier one although the central residue is an integer, while $M=2$
gives one central eigenvalue $4$. Conversely, if the conditions hold, take $[\rho(1-\rho)]^{-1}$ with multiplicity
$S_\rho$ for each noncentral pair and $4$ with multiplicity $S_{1/2}/2$; this diagonal $T$ is trace class, its reciprocal
mass being $1/M$ times that of $C_M$, and $\det(I-vT)^M=f_M(v)$; logarithmic differentiation gives the identity for $L$.

Only finitely many rational weights occur, so the denominators of the $S_\rho$, and of $S_{1/2}/2$, divide one common
integer even though the zero set is infinite; an integer multiplier is admissible exactly when it clears all of them,
and the least one is their least common multiple. Weights $1$ and $1/d$ make $M=2d$ admissible. Finally, near $v=0$,
$\frac1M\Tr(C_M(I-vC_M)^{-1})=\frac{\Tr C_M}M+v\frac{\Tr C_M^2}M+\cdots$, whereas $C_M/M$ gives $\Tr C_M^2/M^2$ at $v$;
these differ for $M>1$ because $\Tr C_M^2>0$.
\end{proof}

\begin{corollary}[Inverse-closed families]\label{cor-inverse}
If $I$ has an involution $i\mapsto i^\vee$ with $F_i^\vee$ a nonzero multiple of $F_{i^\vee}$ and
$\alpha_{i^\vee}=\alpha_i$, then $S_\rho=\ord_\rho F_0+\sum_i\alpha_i\ord_\rho F_i$ and
$L=F_0'/F_0+\sum_i\alpha_iF_i'/F_i$.
\end{corollary}

\begin{proof}
Reindex the terms with $i^\vee$; constant factors drop out of orders and logarithmic derivatives, and the invariant
weights make the two half-sums equal.
\end{proof}

\subsection{Primitive Dirichlet families}\label{sec-dirichlet}

For a primitive nonprincipal character $\chi$ of conductor $q$, with $\chi(-1)=(-1)^\kappa$, $\kappa\in\{0,1\}$, use
the completion $F_\chi(s)=(q/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)L(s,\chi)$, with dual $F_{\overline\chi}$; the
functional equation gives reciprocal root numbers \citep[\S25.15(i), (25.15.5)--(25.15.6)]{DLMF}. These functions are
entire, nonzero at $0$ and $1$, with zeros only in the open strip \citep[Theorems~3.8, 3.10 and~3.11]{KedlayaANT},
reflection giving the other boundary. Their order is at most one by the theta-integral argument of
\citet[\S\S6.1--6.2]{KedlayaANT}: with $\vartheta_\chi(t)=\sum_nn^\kappa\chi(n)e^{-\pi n^2t/q}$,
\[
 F_\chi(s)=\tfrac12\int_1^\infty\vartheta_\chi(t)t^{(s+\kappa)/2}\,\frac{dt}t
 +\tfrac{\epsilon_\chi}2\int_1^\infty\vartheta_{\overline\chi}(t)t^{(1-s+\kappa)/2}\,\frac{dt}t,
\]
both theta series are $O(e^{-ct})$ on $t\geq1$, and on $|s|\leq r$ the integrals are bounded by gamma integrals of index
$O(r)$, hence by $\exp(O(r\log(r+2)))$.

For a finite family $I$ of such characters with positive rational weights $\alpha_\chi$, put
\begin{align*}
 G_\chi(X)&=\sum_{n\leq X}\Lambda(n)\chi(n)(X/n-1)+\frac{L'}L(1,\chi)X,\qquad
 G_I(X)=G_\zeta(X)+\sum_{\chi\in I}\alpha_\chi\Re G_\chi(X),\\
 A_\zeta(s)&=\frac1s+\frac1{s-1}-\tfrac12\log\pi+\tfrac12\psi_\Gamma(s/2),\qquad
 A_\chi(s)=\tfrac12\log(q/\pi)+\tfrac12\psi_\Gamma((s+\kappa)/2),\\
 A_I&=A_\zeta+\sum_{\chi\in I}\frac{\alpha_\chi}2(A_\chi+A_{\overline\chi}),\qquad
 b_I=1+\gamma_E+\sum_{\chi\in I}\frac{\alpha_\chi}2\Bigl(\frac{L'}L(1,\chi)+\frac{L'}L(1,\overline\chi)\Bigr),
\end{align*}
with $\psi_\Gamma=\Gamma'/\Gamma$, and let $L_I$ be~\eqref{eq-family-L} for these completions.

\begin{proposition}[The weighted scalar transform]\label{prop-character-transform}
For $\Re s>1$,
\[
 \Phi_I(s):=\int_1^\infty G_I(X)X^{-s-1}\,dX=\frac{A_I(s)-L_I(s)}{s(s-1)}-\frac1{(s-1)^2}+\frac{b_I}{s-1},
\]
and $L_I(s)=\frac{2s-1}M\Tr(C_M(I-s(1-s)C_M)^{-1})$ by Theorem~\ref{thm-families}. At a zero $\rho$ in the open strip
the continued transform has residue $S_\rho/[\rho(1-\rho)]\neq0$, positive real when $\rho$ is real; no sign is
asserted at nonreal poles.
\end{proposition}

\begin{proof}
Absolute convergence gives $\int_1^\infty G_\chi(X)X^{-s-1}dX=-\frac{L'/L(s,\chi)}{s(s-1)}+\frac{L'/L(1,\chi)}{s-1}$. For
real $X$, conjugating the character conjugates $G_\chi(X)$, constant term included, so its real part is half the sum of
the two dual ramps. Adding these to~\eqref{eq-ramp-mellin} and using $F_\chi'/F_\chi=A_\chi+L'/L(\cdot,\chi)$ and
$F_0'/F_0=A_\zeta+\zeta'/\zeta$ gives the formula. In the open strip the gamma terms and $s(s-1)$ cause no poles, and
the residue of $L_I$ is $S_\rho>0$ because all weights are positive.
\end{proof}

The finite family in Alp\"oge's original development is a specialization of this, not an extra hypothesis on
operators. Its structure \texttt{KSet} is a finite set of primitive characters containing the unit and closed under
inverses, with an optional distinguished character that is odd and real; for a level $o\geq0$ the weights are $1$ on
the unit and on the distinguished character and $1/(3o+1)$ on the others (\texttt{Level.Nt}, \texttt{Level.wt},
\texttt{Level.Gm} and the construction \texttt{level\_family} in the pinned source, \citealp{Alpoge2026OriginalLean};
the precise locators are \texttt{PrimePairSizeCondition}, with \texttt{PChar} and \texttt{KSet};
\texttt{ExplicitFormulaErrorOfHostConditions}; and \texttt{PrimitiveCosets/LevelFamily}). A real character is its own
inverse, so the weights are inverse-invariant, Corollary~\ref{cor-inverse} applies, and $M=2(3o+1)$ suffices. The
general \texttt{CharFamily} does not itself require primitivity or inverse closure. The declarations
\texttt{mellin\_Gchi\_of\_ne\_one} and \texttt{mellin\_Gchi\_modOne} state exactly the Mellin normalizations above for
$\Re s>1$. The source's endpoint uses a scalar one-sided window bound and a scalar meromorphic transform; positive
weights prevent cancellation of the poles but do not identify that scalar function with a positive operator, which is
the separate translation of Proposition~\ref{prop-character-transform}. The declarations \texttt{allChi} and
\texttt{critAll} give the Dirichlet zero theorem, externally verified as reported by \citet{Sutherland2026OriginalRH}
and \citet{Rubinstein2026OriginalGRH}; as a known input they give $0\leq C_M\leq4I$ for these primitive families. The
construction proves nothing for general Hecke or automorphic $L$-functions.

\section{Positive approximations and the two obstructions}\label{sec-obstructions}

\begin{maintheorem}[Two obstructions]\label{thm-obstructions}
There are no $T\in\Sone$, $a\in\mathbb C$ and $c\neq0$ with $\Xi(t)=c\det(I+(t-a)T)$ for all $t$. On any Hilbert space
with mutually orthogonal rank-one projections $P_n$, $n\geq2$, the operators
$A(s)=\sum_{n\geq2}\Lambda(n)n^{-s}P_n$, $\Re s>1$, are normal and trace class, with $\Tr A(s)=-\zeta'(s)/\zeta(s)$
and $\det(I-wA(s))=\prod_{n\geq2}(1-w\Lambda(n)n^{-s})$; for real $s>1$ they are positive and their finite sums
converge in trace norm. Nevertheless $\det(I-awA(2))$, for any $a\neq0$, is not $G(w)$ times a zero-free entire
function.
\end{maintheorem}

\begin{proposition}[Finite and positive approximations]\label{prop-approx}
For an endomorphism $A$ of a complex space of finite dimension $d$, $\det(I-wA)=\sum_{j=0}^d(-w)^j\Tr(\Lambda^jA)$; so a
fixed finite matrix with polynomial entries has a polynomial determinant, and neither it nor any polynomial equals $G$.
If positive finite-rank operators $A_N$ on one Hilbert space converge in trace norm to $T$, then $T\geq0$ and, for
$|w|\leq R$,
\[
 |\det(I-wA_N)-\det(I-wT)|\leq R\|A_N-T\|_1\exp\bigl(R\max(\|A_N\|_1,\|T\|_1)\bigr),
\]
so the determinants converge locally uniformly. If the limit is separately shown to be $G$, the Riemann hypothesis
follows; trace-norm convergence alone does not make that identification.
\end{proposition}

\begin{proof}
After triangularization the diagonal entries of $\Lambda^jA$ are the products of $j$ distinct diagonal entries of $A$,
which is the exterior formula; it is the finite form of the exterior-power operations of SGA~6, Expos\'e~V, 2.1--2.2.1,
with the power-sum relation~(7.1.1) \citep{BerthelotSGA6V}. A finite Leibniz expansion gives the polynomial assertion,
and $G$, with infinitely many zeros and $G(0)=1$, is no polynomial. Trace-norm convergence implies norm convergence, so
$\langle f,Tf\rangle=\lim\langle f,A_Nf\rangle\geq0$ and $T$ is self-adjoint. For the bound, interpolate between $A_N$
and $T$: Grothendieck's mixed Hilbert-space coefficient estimate \citep[Chapter~I, \S2, (1)--(4), p.~328; Chapter~II,
\S2, Proposition~1, pp.~346--348]{Groth1956Fredholm} bounds the derivative of the degree-$n$ coefficient by
$\|A_N-T\|_1K^{n-1}/(n-1)!$ with $K=\max(\|A_N\|_1,\|T\|_1)$, every interpolated operator having trace norm at most $K$;
integrating over the unit interval, multiplying by $|w|^n$ and summing gives the bound. If $\det(I-wT)=G(w)$, every
$\gamma_j^2$ is the reciprocal of a positive eigenvalue, so every $\gamma_j$ is real.
\end{proof}

The polynomial obstruction concerns a fixed size; it does not rule out limits of increasing rank or matrices whose
entries already contain the function under study.

\begin{proof}[Proof of Theorem~\ref{thm-obstructions}]
Suppose $\Xi(t)=c\det(I+(t-a)T)$. A zero $\gamma$ is not $a$, where the determinant is $1$, and contributes the
eigenvalue $1/(a-\gamma)$ of $T$ with the same algebraic multiplicity; the eigenvalues of a trace-class operator are
absolutely summable (hexagon:2611.01497). But~\eqref{eq-zero-count} gives, for large $k$, at least $c_12^kk$ zeros with
$2^k<\Re\gamma\leq2^{k+1}$, each contributing at least $1/(|a|+2^{k+1}+1)$ because $|\Im\gamma|<1/2$; so the shells
contribute at least $c_2k$ and the sum diverges.

For the second assertion, the orthogonal ranges of the $P_n$ make $A(s)$ diagonal, zero on the complement. Since
$\Lambda(n)\leq\log n$, $\sum_n\Lambda(n)n^{-\sigma}<\infty$ for $\sigma>1$, so $A(s)$ is normal and trace class with
$\|A(s)-A_N(s)\|_1=\sum_{n>N}\Lambda(n)n^{-\Re s}$ for the truncations $A_N(s)$. Its trace is the classical series for
$-\zeta'(s)/\zeta(s)$ and its determinant the displayed product; real $s>1$ makes all coefficients nonnegative. The zeros
of $\det(I-wA(2))$ are the $n^2/\Lambda(n)$ with $\Lambda(n)>0$; $n^2/\Lambda(n)\leq R$ forces $n^2\leq R\log n$, hence
$n<R$ and $n\leq\sqrt{R\log R}$ for large $R$, so their number in $|w|\leq R$ is $O(\sqrt{R\log R})$. The zeros of $G$ are
the $\gamma_j^2$, one from each reflection pair, and since $|\Im\gamma_j|<1/2$ their count in $|w|\leq R$ lies between
$N(\sqrt{R-1/4})$ and $N(\sqrt R)$, which is $\frac{\sqrt R}{4\pi}\log R+O(\sqrt R)$ by~\eqref{eq-zero-count}. Rescaling the
variable by a nonzero constant keeps the smaller growth, and a zero-free factor changes no zeros, so the counts are
incompatible.
\end{proof}

The argument uses only orthogonal rank-one projections, so no other Hilbert-space realization of the same diagonal
operator, such as the convolution realization of Theorem~\ref{thm-convolution}, can remove it. The arithmetic kernel
supplies the multiplicities with its established positivity; the prime weights $\Lambda(n)n^{-2}$ do not.

\part*{Part II. Alp\"oge's period identities}

\section{Weighted paths and Fourier matrices}\label{sec-paths}

Path sums of quadratic forms over finite fields occur in the source as moments; the point of the first result is that
they are moments of a matrix with the two endpoints held outside, which is what makes the sharp bound and the
distinction between paths and cycles visible.

\begin{maintheorem}[Weighted quadratic paths]\label{thm-paths}
Let $q$ be a prime power, $\psi$ a nontrivial additive character of $\mathbb F_q$, $h\in\mathbb F_q^\times$ and
$t:\mathbb F_q\to[0,\infty)$. For $k\geq1$ let $Q_k(x)=\sum_{i=1}^{k-1}x_ix_{i+1}$,
$S_k(h)=\sum_{x\in\mathbb F_q^k}\prod_it(x_i)\psi(hQ_k(x))$, $N_k=\sum_{Q_k(x)=0}\prod_it(x_i)$ and $M=\sum_xt(x)$. With
$D=\operatorname{diag}(t)$, $a_x=\sqrt{t(x)}$, $K_h(x,y)=\psi(hxy)$, $A=D^{1/2}K_hD^{1/2}$ and $P=aa^*$,
\begin{align}
 S_k(h)&=a^*A^{k-1}a=\Tr(A^{k-1}P),\label{eq-path-moment}\\
 \Tr A^k&=\sum_{x_1,\ldots,x_k}\prod_it(x_i)\,\psi\Bigl(h\Bigl(\sum_{i<k}x_ix_{i+1}+x_kx_1\Bigr)\Bigr),\label{eq-cycle-moment}\\
 \sum_{k\geq1}S_k(h)z^{k-1}&=-\partial_u\log\det(I-zA-uP)\big|_{u=0}\quad\text{for small }z.\label{eq-inserted}
\end{align}
For $k\geq2$, with counting-measure norms,
\begin{equation}\label{eq-path-bound}
 qN_k=M^k+R_k,\qquad|R_k|\leq(q-1)q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2},
\end{equation}
with equality for $t=1$ and every odd $k\geq3$ (at $k=2$ the zero exponent is read as one, also for $t=0$). Over the
ring $\mathbb Z/q\mathbb Z$, $q\geq2$, with $\psi_h(x)=e^{2\pi ihx/q}$, the valid bound is
\begin{equation}\label{eq-composite-bound}
 |R_k|\leq q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2}\sum_{h=1}^{q-1}\gcd(h,q)^{(k-1)/2},\qquad k\geq2;
\end{equation}
the field bound fails for $q=4$, $t=1$, $k=3$, and the form of~\eqref{eq-path-bound} also fails at $k=1$ for some weights
over a prime field. For $q=3$, $h=1$, $t=1$ and $\psi(x)=e^{2\pi ix/3}$, $K_h$ has eigenvalues $\sqrt3,-\sqrt3,i\sqrt3$,
while $S_3=9$, $\Tr K_h^2=3$ and $\Tr K_h^3=-3i\sqrt3$; it is not self-adjoint and no nonzero multiple of it is positive
(the conjugate character conjugates the last two values).
\end{maintheorem}

The insertion $P$ in~\eqref{eq-path-moment} is essential: an open path does not acquire its closing edge by writing a
trace. This is a precise finite obstruction to identifying the path sums with traces of powers of a positive
operator; it does not exclude other positive models.

\begin{proof}
Along an open path the product of the entries of $A$ leaves one square root of each endpoint weight, which the two
factors $a$ supply; so $S_k=a^*A^{k-1}a$, including $S_1=a^*a=M$, and $\Tr(Qaa^*)=a^*Qa$ gives the second form. In
$\Tr A^k$ the last entry runs from $x_k$ to $x_1$, which is~\eqref{eq-cycle-moment}. For small $z$, with
$R_z=(I-zA)^{-1}$, the rank-one determinant identity $\det(I-zA-uP)=\det(I-zA)(1-u\,a^*R_za)$ and the Neumann series
give~\eqref{eq-inserted}.

Character orthogonality gives $K_hK_h^*=qI$, so $\|K_h\|=\sqrt q$. For $k\geq2$,
$S_k(h)=t^{\mathsf T}K_hDK_hD\cdots DK_ht$ with $k-1$ factors $K_h$ and $k-2$ factors $D$, so
$|S_k(h)|\leq\|t\|_2^2q^{(k-1)/2}\|t\|_\infty^{k-2}$, and $q\mathbf1_{\{Q_k=0\}}=\sum_h\psi(hQ_k)$ gives
$qN_k=M^k+\sum_{h\neq0}S_k(h)$, hence~\eqref{eq-path-bound}. For $t=1$, $K_h^2=qJ$ with $Jv(x)=v(-x)$, and for
$k=2m+1\geq3$, $J\mathbf1=\mathbf1$ gives $S_k(h)=q^{m+1}$ and $R_k=(q-1)q^{m+1}$, the bound, in every characteristic.

Over $\mathbb Z/q\mathbb Z$, $(K_hK_h^*)_{x,x'}=q\mathbf1_{\{h(x-x')\equiv0\}}$; with $g_h=\gcd(h,q)$ the coordinates
fall into classes of size $g_h$, the matrix is a direct sum of $q$ times all-ones $g_h\times g_h$ blocks, and
$\|K_h\|=\sqrt{qg_h}$, which gives~\eqref{eq-composite-bound}. For $q=4$, $k=3$, $t=1$: $Q_3=x_2(x_1+x_3)$, each $x_2$
admits $4\gcd(x_2,4)$ pairs, so $N_3=32$ and $R_3=64$, against $48$ from the field form and $64$ from the corrected
one. For $k=1$, $q=3$ and weights $(1,\tfrac12,0)$, $R_1=2M=3$ exceeds $2\|t\|_2^2/\|t\|_\infty=5/2$. Finally, for
$\omega=e^{2\pi i/3}$ the matrix $K$ has the eigenvector $(0,1,-1)$ with eigenvalue $\omega-\omega^2=i\sqrt3$, and on
vectors $(a,b,b)$ it acts by $(a,b)\mapsto(a+2b,a-b)$, with characteristic polynomial $X^2-3$; so the eigenvalues are
$\sqrt3,-\sqrt3,i\sqrt3$, giving the traces. The entry $\omega$ on the diagonal rules out self-adjointness, and a
nonzero multiple has two opposite nonzero eigenvalues, which cannot both be nonnegative.
\end{proof}

\section{The signed Gram scalar and the Berezin kernel}\label{sec-gram}

Let $r,k\geq0$, $q=r+1$, and let $h(u,v)=u^*Hv$ be a nondegenerate Hermitian form of signature $(r+k,r+1)$ on
$\mathbb C^{2r+k+1}$. Let $E,F$ have $r$ linearly independent columns, and assume
\begin{equation}\label{eq-gram-hypotheses}
 E^*HE=F^*HF=0,\quad E^*Hz=0,\quad F^*Hy=0,\quad h(z,z)=-T<0,\quad h(y,y)=-T'<0.
\end{equation}
Put $C=E^*HF$, $b=E^*Hy$, $c=z^*HF$, $d=z^*Hy$, $Z=\left(\begin{smallmatrix}C&b\\c&d\end{smallmatrix}\right)$ and
$S=|\det Z|^2-TT'|\det C|^2$, the empty matrix having determinant one. This is the scalar of Alp\"oge's \texttt{GGram}
and \texttt{GNonneg} \citep{Alpoge2026OriginalLean}; the proof of \texttt{gNonneg\_of}, lines 302--397 of the public
\texttt{GNonneg} module, already obtains balanced inertia and the product of absolute eigenvalues, and that mechanism is
the source's. The next theorem gives its linear-algebra form and an explicit projection norm, and decides which
stronger interpretations hold.

\begin{maintheorem}[The signed Gram scalar]\label{thm-gram}
Under~\eqref{eq-gram-hypotheses}, with $X=[E,z,F,y]$ and $M_X=X^*HX$, $S=(-1)^q\det M_X\geq0$. If $M_X$ is nonsingular
its signature is $(q,q)$ and $S=\prod_j|\lambda_j(M_X)|>0$; otherwise $S=0$. If $\det C\neq0$, put
$U=\operatorname{im}E+\operatorname{im}F$, $x=z-E(C^*)^{-1}c^*$, $y_0=y-FC^{-1}b$, $s=d-cC^{-1}b$,
$V_+=U^\perp\cap x^\perp$ and $p=y_0+(s/T)x$. Then $V_+$ is positive definite of dimension $k$, $p\in V_+$, and
\begin{equation}\label{eq-projection-norm}
 S=|\det C|^2T\,h(p,p)=\|\sqrt T(\det C)p\|_{V_+}^2;
\end{equation}
if $\det C=0$, then $S=|\det Z|^2$. This includes $r=0$, and for $k=0$ the scalar is zero. The signed exterior form
$(-1)^qh^{[2q]}$ is positive on each nonsingular line $\Lambda^{2q}(\operatorname{im}X)$; on all of
$\Lambda^{2q}\mathbb C^{2r+k+1}$ it is indefinite for $k\geq2$, a positive line for $k=1$ and zero for $k=0$, and a
nonzero wedge with singular Gram matrix is null. Nevertheless, for $r=0$, $k=2$ and $H=\operatorname{diag}(1,1,-1)$, the
kernel $K(z,z')=|h(z,z')|^2-1$ on vectors with $h(z,z)=h(z',z')=-1$ is neither positive definite nor conditionally
negative semidefinite, and the same holds for $(|h(z,z')|^2-T(z)T(z'))/(T(z)T(z'))$ on negative vectors; neither is a
squared Hilbert distance or a pointwise limit of positive definite kernels. On $U(2,1)$, with $z_0=(0,0,1)^T$, the
function $F(g)=|h(z_0,gz_0)|^2-1$ is not of positive type, so it is not $\Tr(A\pi(g))$ for a unitary representation
$\pi$ and a positive $A\in\Sone$, nor a pointwise limit of such functions.
\end{maintheorem}

\begin{proof}
In the column order $[E,z,F,y]$,
\[
 M_X=\begin{pmatrix}0&0&C&b\\0&-T&c&d\\C^*&c^*&0&0\\b^*&\overline d&0&-T'\end{pmatrix}.
\]
A nonzero term of the determinant expansion uses both entries $-T,-T'$ or neither: if one row of the first block of $q$
rows uses its own block, the column counts force a row of the other block to do the same. The terms without them give
$(-1)^q|\det Z|^2$, those with both give $TT'(-1)^r|\det C|^2$, and since $q=r+1$ the sum is $(-1)^qS$, also for
singular $C$. If $M_X$ is nonsingular, $X$ is injective, and $\operatorname{im}[E,z]$ has dimension $q$ ($z$ is not in
the isotropic $\operatorname{im}E$, having negative norm) and is negative semidefinite. Projection of a negative
semidefinite subspace to the negative eigenspace of a nondegenerate form is injective, so the restriction of $h$ to
$\operatorname{im}X$ has negative index at least $q$, and at most the ambient $q$; with dimension $2q$ its signature is
$(q,q)$, and $(-1)^q\det M_X=\prod_j|\lambda_j|>0$. This is the balanced-inertia argument of the source.

If $\det C\neq0$, the Gram matrix of $U$ is $\left(\begin{smallmatrix}0&C\\C^*&0\end{smallmatrix}\right)$, so $U$ is
nondegenerate of signature $(r,r)$ and $U^\perp$ has signature $(k,1)$. The formulas give $x,y_0\in U^\perp$ (for
example $F^*Hx=c^*-C^*(C^*)^{-1}c^*=0$ and $E^*Hx=0$), and isotropy with~\eqref{eq-gram-hypotheses} gives $h(x,x)=-T$,
$h(y_0,y_0)=-T'$ and $h(x,y_0)=s$. The negative line of $x$ exhausts the negative index of $U^\perp$, so $V_+$ is
positive definite of dimension $k$; $h(x,p)=0$ and $h(p,p)=-T'+|s|^2/T$; and $\det Z=(\det C)s$
gives~\eqref{eq-projection-norm}. For $k=0$ the $2q$ columns lie in a space of dimension $2q-1$, so $M_X$ is singular.

On a decomposable wedge the exterior form is the Gram determinant, which gives positivity on a nonsingular balanced
line. In an orthogonal basis with $q$ negative and $q+k-1$ positive vectors, a wedge of length $2q$ with $m$ negative
members has signed form of sign $(-1)^{q+m}$; for $k\geq2$ both $m=q$ and $m=q-1$ occur, with opposite signs; for $k=1$
only the top wedge exists; for $k=0$ the exterior power is zero. For the kernels take $z(t)=(\sinh t,0,\cosh t)$; then
$h(z(s),z(t))=-\cosh(t-s)$ and $K(z(s),z(t))=\sinh^2(t-s)$. At $s=0$, $t=a\neq0$ the matrix
$\left(\begin{smallmatrix}0&c\\c&0\end{smallmatrix}\right)$, $c=\sinh^2a$, has eigenvalues $\pm c$, and positive
semidefiniteness passes to pointwise limits, so no limit representation exists. For the points $-a,0,a$ with
coefficients $1,-2,1$ the conditional form is $2\{\sinh^2(2a)-4\sinh^2a\}=8\sinh^4a>0$, whereas squared Hilbert
distances would give $-2\|\sum c_iv_i\|^2\leq0$. The scale-invariant kernel restricts to the same example. The boosts
carrying $z_0$ to $z(t)$ lie in $U(2,1)$, so $F$ is not of positive type; but for positive trace-class
$A=\sum_na_ne_ne_n^*$, $\sum_{i,j}\overline{c_i}c_j\Tr(A\pi(g_i^{-1}g_j))=\sum_na_n\|\sum_jc_j\pi(g_j)e_n\|^2\geq0$, and
this persists under pointwise limits.
\end{proof}

Normalizing and inverting the scalar changes the kernel, and the result is positive:

\begin{maintheorem}[The Berezin kernel and finite measures]\label{thm-berezin}
Let $k\geq1$, $h=\operatorname{diag}(I_k,-1)$ and $T(z)=-h(z,z)>0$. For every $a>0$,
\begin{equation}\label{eq-berezin}
 F_a([z],[z'])=\Bigl(\frac{T(z)T(z')}{|h(z,z')|^2}\Bigr)^a=\frac{(1-\|x\|^2)^a(1-\|y\|^2)^a}{|1-\langle x,y\rangle|^{2a}}
\end{equation}
is a continuous $U(k,1)$-invariant positive definite kernel on negative lines, identified with the ball
$\mathbb B^k$ by $[z]=[(x,1)]$, with diagonal one, and with an explicit continuous unit-vector feature map
$x\mapsto v_x$ into a separable Hilbert space $\mathcal H_a$. For every finite positive Radon measure $\nu$ on
$\mathbb B^k$, $T_{a,\nu}=\int v_xv_x^*\,d\nu(x)$ is a Bochner integral in $\Sone$, positive, of trace
$\nu(\mathbb B^k)$, a trace-norm limit of finite positive rank-one sums in $\mathcal H_a$, and
\begin{equation}\label{eq-measure-fredholm}
 \det(I-wT_{a,\nu})=\sum_{n\geq0}\frac{(-w)^n}{n!}\int_{(\mathbb B^k)^n}\det[F_a(x_i,x_j)]\,d\nu^n,
\end{equation}
converging absolutely and locally uniformly. For $\nu=\sum_{j\leq N}b_j\delta_{x_j}$, $b_j\geq0$, this is
$\det[\delta_{ij}-w\sqrt{b_ib_j}F_a(x_i,x_j)]$; zero weights, repeated points and rank deficiency are allowed.
\end{maintheorem}

The positivity of~\eqref{eq-berezin} is known: it is Neretin's normalized Berezin kernel $M_\theta$ with $\theta=2a$
\citep[\S\S3.2--3.3]{Neretin2001}, and his monomial expansion (\S3.4, (3.4)--(3.5)) gives the feature coordinates below.
What is added is the operator, its trace norm and its determinant in that one space. The construction contains no data
from the zeros, and positivity alone does not identify the determinant with $G$.

\begin{proof}
Every negative line has a unique representative $(x,1)$ with $\|x\|<1$, and $h((x,1),(y,1))=\langle x,y\rangle-1\neq0$;
scaling cancels from the ratio and $h$-unitary maps preserve it. For $\alpha\in\mathbf N^k$ put
$\phi_a(x)_\alpha=(1-\|x\|^2)^{a/2}\sqrt{(a)_{|\alpha|}/\alpha!}\,x^\alpha$, with $(a)_m=a(a+1)\cdots(a+m-1)$. The
binomial and multinomial expansions of Neretin's formula give
$\langle\phi_a(x),\phi_a(y)\rangle=(1-\|x\|^2)^{a/2}(1-\|y\|^2)^{a/2}(1-\langle x,y\rangle)^{-a}$, with the binomial branch on
the disc, and $\|\phi_a(x)\|=1$; so $v_x=\phi_a(x)\otimes\overline{\phi_a(x)}$ in
$\ell^2(\mathbf N^k)\otimes\overline{\ell^2(\mathbf N^k)}$ has $\langle v_x,v_y\rangle=F_a(x,y)$, which also shows norm
continuity; one may pass to the closed span. Since $\|vv^*-ww^*\|_1\leq2\|v-w\|$ for unit vectors, $x\mapsto v_xv_x^*$ is
trace-norm continuous with trace one, so the integral is a Bochner integral in $\Sone$, positive, with trace
$\nu(\mathbb B^k)$. Finite approximations come from a compact set of small complementary mass, partitioned into pieces
of small oscillation of the rank-one map, with one point and its mass from each piece.

For the series, compress by increasing finite-rank projections $P_m\to I$; $T_m=P_mT_{a,\nu}P_m\to T_{a,\nu}$ in trace
norm by the rank-one estimate and dominated convergence. Finite-dimensional Cauchy--Binet under the integrals gives
$\Tr(\Lambda^nT_m)=\frac1{n!}\int\|P_mv_{x_1}\wedge\cdots\wedge P_mv_{x_n}\|^2\,d\nu^n$ (expanding the squared
coordinate determinants over two permutations, Fubini turns the entries into those of $T_m$, and the $n!$ orderings of
the variables contribute equally). The Gram determinants lie in $[0,1]$ and converge to $\det[F_a(x_i,x_j)]$; dominated
convergence and the trace-norm continuity of the Fredholm coefficients give~\eqref{eq-measure-fredholm}, each coefficient
being at most $\nu(\mathbb B^k)^n/n!$. For an atomic measure, $Ae_j=\sqrt{b_j}v_{x_j}$ gives $T_{a,\nu}=AA^*$,
$A^*A=[\sqrt{b_ib_j}F_a(x_i,x_j)]$ and $\det(I-wAA^*)=\det(I-wA^*A)$.
\end{proof}

\section{Period frames and the limit they require}\label{sec-frames}

In Alp\"oge's development each diagonal period operator is the rank-one operator
$\eta\mapsto\langle l(v),\eta\rangle\,l(v)$ of a Bessel functional $l$ and a vector $v$, and the period identities of a
family are weighted sums of such pieces. The question of this section is what these sums can converge to: when a
weighted sum of rank-one pieces is a positive trace-class operator, and which determinants such limits can have. (In
the source the factorization is the premise \texttt{IsBeL}; it takes the first vector in the smooth domain and the
second in a distinguished domain, so setting them equal needs both memberships. The family statements
\texttt{exists\_family\_functionals} and \texttt{bessel\_functional\_l2\_bound\_and\_isometry} keep finite targets,
a numerical cutoff and representation hypotheses; the latter gives an integrated inequality, with equality under a
nonvanishing condition \citep{Alpoge2026OriginalLean}.)

\begin{maintheorem}[Period frames and continuation]\label{thm-frames}
Let $W$ be a Hilbert space. For each $j$ let $l_j$ be a map into $W$ and $d_j>0$, and suppose an operator-valued
expression satisfies $\operatorname{be}_j(x,v)\eta=\langle l_j(v),\eta\rangle l_j(x)$ on two specified vector domains.
Choose $v_j$ in their intersection, $t_j\geq0$, and put $a_j=\sqrt{t_jd_j}\,l_j(v_j)$. For finite $I$,
\begin{align}
 A_I&=\sum_{j\in I}t_jd_j\operatorname{be}_j(v_j,v_j)=\sum_{j\in I}a_ja_j^*\geq0,\qquad\Tr A_I=\sum_{j\in I}\|a_j\|^2,
 \label{eq-period-frame}\\
 \det_W(I-wA_I)&=\det_{\mathbb C^I}\bigl(I-w[\langle a_i,a_j\rangle]\bigr)
 =\sum_{J\subset I}(-w)^{|J|}\Bigl\|\bigwedge_{j\in J}a_j\Bigr\|^2.\label{eq-frame-minors}
\end{align}
For a countable family in one Hilbert space, including one obtained by specified compatible isometric embeddings, the
partial sums converge in trace norm if and only if
\begin{equation}\label{eq-frame-gate}
 \sup_N\Tr A_{\{1,\ldots,N\}}<\infty\iff\sum_jt_jd_j\|l_j(v_j)\|^2<\infty;
\end{equation}
the limit $A\geq0$ has $\Tr A=\sum_j\|a_j\|^2$ and $\|A-A_{\{1,\ldots,N\}}\|_1=\sum_{j>N}\|a_j\|^2$, and its
determinant is the locally uniform limit of the finite ones. If $W$ has fixed finite dimension $d$, every such
determinant, and every locally uniform limit of them, has degree at most $d$. An identity $d_j\int\|l_j(\sigma_j(g)v)\|^2\,d\nu(g)=\|v\|^2$ bounds neither
individual point values nor their weighted sum, and positive $d_I$ do not make coefficients
$\epsilon_I\kappa_{1,I}\overline{\kappa_{0,I}}d_I$, $\epsilon_I=\pm1$, into positive Gram minors, even when the two
$\kappa$ factors coincide.
\end{maintheorem}

\begin{proof}
At $x=v=v_j$ the factorization gives $t_jd_j\operatorname{be}_j(v_j,v_j)=a_ja_j^*$, positive with trace $\|a_j\|^2$. With
$Le_j=a_j$ from $\mathbb C^I$ to $W$, $A_I=LL^*$ and $L^*L$ is the Gram matrix; $\det(I-wLL^*)=\det(I-wL^*L)$ and the
expansion in principal minors, each the squared norm of a wedge, give~\eqref{eq-frame-minors}. For $M>N$ the difference
of partial sums is positive of finite rank with trace norm $\sum_{N<j\leq M}\|a_j\|^2$, so bounded traces make the
partial sums Cauchy in $\Sone$; norm convergence passes positivity to the limit, continuity of the trace gives its
trace and tail, and conversely trace-norm convergence bounds the traces. The determinants converge by the
trace-norm continuity of Fredholm determinants (hexagon:2611.01497); compatible isometric embeddings, not mere equality
of dimensions, are what identify the partial sums. In dimension $d$ the characteristic determinants have degree at
most $d$, and Cauchy's formula passes this to locally uniform limits, so no such limit is $G$. For the point values, take $\varphi\in C_c(\mathbb R)$ with
$\|\varphi\|_2=1$ and $\varphi(0)\neq0$; then $f_n(x)=\sqrt n\varphi(nx)$ has $\|f_n\|_2=1$ and $|f_n(0)|\to\infty$, and with
$t_j=2^{-j}$ the terms $t_j|f_{2^j}(0)|^2=|\varphi(0)|^2$ do not sum. (This shows what the integrated identity does not
imply; it is not a claim that these functions are Bessel coefficients.) Finally, with
$\kappa_{1,I}=\kappa_{0,I}$ the coefficient is $\epsilon_I|\kappa_{0,I}|^2d_I$, negative when $\epsilon_I=-1$.
\end{proof}

In the source's family statements (the existence and integrated-growth statements linked in
Section~\ref{sec-convolution}) the integer shifts $\nu\in\mathbb Z^n$ of a family satisfy $\sum_i|\nu_i|\leq Q$
together with $100(Q+1)\leq\min(ga,h)$, where $ga$ and $h$ are fixed finite parameters of those statements ($Q$ is
written $q_0$ there). With those parameters fixed, $Q$ is bounded, so these families do not by themselves give the
infinite families to which~\eqref{eq-frame-gate} applies; enlarging the parameters changes the hypotheses.

The source's \texttt{TensH} allows both signs, and its exterior-pairing and leading-minor formulas keep the
coefficient $\epsilon_I\kappa_{1,I}\overline{\kappa_{0,I}}d_I$. For a signed period expansion to be the characteristic
determinant of a frame, one would need for every degree $n$
\begin{equation}\label{eq-needed-minors}
 c_n=\sum_{J\subset I,\ |J|=n}\Bigl\|\bigwedge_{j\in J}a_j\Bigr\|^2=\Tr(\Lambda^nA_I),
\end{equation}
where $c_n$ is the complete signed coefficient after all period factors and summations are combined. Signed terms
can combine to a nonnegative total, so one negative sign does not refute~\eqref{eq-needed-minors}; but positivity of
the $d_I$ cannot prove it, and an infinite determinant also needs the common space and the summability
of~\eqref{eq-frame-gate}.

\section{The Bessel convolution model}\label{sec-convolution}

We make the analytic input explicit. Let $\mathsf G=U(H)$ for a Hermitian matrix of signature $(r+k,r+1)$, $k\geq1$, with an
orthogonal coordinate decomposition
\begin{equation}\label{eq-boost-block}
 H=\operatorname{diag}(1,-1)\oplus H_{\mathrm{rest}}.
\end{equation}
Let $\sigma$ be a strongly continuous irreducible unitary representation on $H_\sigma$, $\|w_0\|=1$,
$D=\Span\{\sigma(g)w_0\}$, $\mu_{\mathsf G}$ a nonzero sigma-finite left-invariant Borel measure on $\mathsf G$ and $d>0$, with Schur
orthogonality, integrability included:
\begin{equation}\label{eq-schur}
 \int_{\mathsf G}\langle v,\sigma(g)u\rangle\overline{\langle v',\sigma(g)u'\rangle}\,d\mu_{\mathsf G}(g)=d^{-1}\langle u',u\rangle\langle v,v'\rangle
 \qquad(u,u',v,v'\in H_\sigma).
\end{equation}
Let $W_p$ be finite dimensional, $\nu$ a sigma-finite measure on $\mathsf G$ and $l:D\to W_p$ a map, not assumed bounded or
linear. Suppose $f_u(x)=l(\sigma(x)u)$ has measurable representatives in $L^2(\nu;W_p)$ lying in a vector space of
functions $\mathcal D$, and let $\mathcal B$ be the closure of the classes of $\mathcal D$. The two analytic inputs are
the mixed Bessel identity
\begin{equation}\label{eq-mixed-bessel}
 d\int_{\mathsf G}\langle f_v(x),f_u(x)\rangle\,d\nu(x)=\langle v,u\rangle\qquad(u,v\in D),
\end{equation}
and the integrable convolution identity, for unit $u\in D$, $W\in\mathcal D$ and $y\in\mathsf G$, with
$e_u(g)=d\,\overline{\langle u,\sigma(g)u\rangle}$,
\begin{equation}\label{eq-bessel-convolution}
 (\rconv(e_u)W)(y)=\int_{\mathsf G}e_u(g)W(yg)\,d\mu_{\mathsf G}(g)=d\Bigl(\int_{\mathsf G}\langle f_u(x),W(x)\rangle\,d\nu(x)\Bigr)f_u(y).
\end{equation}
These are assumed as known analytic identities; they do not follow from~\eqref{eq-schur} alone.

\emph{Where they come from.} In the source, \texttt{Std} fixes the group, representation, unit cyclic vector, invariant
measure, formal degree, Schur identity and a decay estimate on the dense domain; \texttt{Side} fixes the negative middle
vector, the side representation on a finite-dimensional space and its subgroup measure; the quotient measure is an
extra datum satisfying the Weil integration formula; and \texttt{IsEll} gives nonvanishing and the rank-one Bessel
factorization on the translate span. The quotient-norm theorem proves~\eqref{eq-mixed-bessel}, and
\texttt{GlobalTheory.T.besselModel\_projector\_on\_line} proves~\eqref{eq-bessel-convolution} under \texttt{Std},
\texttt{Side}, \texttt{IsQuotMeas} and \texttt{IsEll}, for $W$ equivariant, of finite quotient $L^2$ norm and almost
everywhere strongly measurable for $\mu_{\mathsf G}$ and $\nu$; integrability of the convolution is part of that theorem. The
source defines $\operatorname{fdegH}(\mu_{\mathsf G},\sigma,u)=\|u\|^4/\int_{\mathsf G}|\langle u,\sigma(g)u\rangle|^2\,d\mu_{\mathsf G}$, and
\texttt{BesselFormalDegreeEqOfSchurOrthogonality} identifies it with $d$, so the unit-vector kernel is exactly $e_u$.
Existence of \texttt{IsEll} is a separate theorem, \texttt{ExistsBesselMapRankOneFactorisationTranslateSpan}, which
needs a smooth cyclic vector, multiplicity one and a nonvanishing condition; the source's Bessel map is linear on
smooth vectors with continuity controlled by seminorms, not globally bounded. Assuming~\eqref{eq-mixed-bessel}
and~\eqref{eq-bessel-convolution} keeps all these distinctions. The public locators are the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/NormIdentityBesselCoefficientQuotientStatement.lean\#L7-L8}{quotient
mixed norm}, the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/BesselModelProjectorOnLineStatement.lean\#L7-L8}{convolution
projector}, the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/BesselFormalDegreeEqOfSchurOrthogonality.lean\#L7-L29}{formal-degree
equality}, the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/ExistsBesselMapRankOneFactorisationTranslateSpanStatement.lean\#L7-L8}{normalized-map
existence}, the family statements
\href{\originalsourceurl/CompanionTheory/AutomorphicTheory/PieriRules/ThetaBesselIsometries/ExistsFamilyFunctionalsStatement.lean\#L17-L18}{existence}
and
\href{\originalsourceurl/CompanionTheory/AutomorphicTheory/PieriRules/ThetaBesselIsometries/FamilySetupBesselGrowthStatement.lean\#L16-L17}{integrated
growth}, and the definitions of the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Definitions/SemilocalFrames/MatrixOfBesselTwoSidedAction.lean\#L40-L62}{representation
and decay hypotheses} and of the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Definitions/Jets/SumIoPrAlt.lean\#L135-L139}{rank-one
factorization}. The external verification reports concern the development as a whole; we claim no execution of it.

\begin{maintheorem}[A common convolution model]\label{thm-convolution}
Under~\eqref{eq-boost-block}--\eqref{eq-bessel-convolution}, $u\mapsto\eta_u=\sqrt d[f_u]$ extends to a linear isometry
$\mathcal J:H_\sigma\to\mathcal B$, and the convolution~\eqref{eq-bessel-convolution} extends uniquely from $\mathcal D$ to
the orthogonal projection $P_u=\eta_u\eta_u^*$ on $\mathcal B$; for unit $u$ its norm and trace are one and its
determinant is $1-w$. The space $H_\sigma$ is infinite dimensional. For an infinite orthonormal sequence $u_j\in D$,
$\eta_j=\mathcal Ju_j$ (the same measures, target, functional, representation and degree for every $j$) and
$\beta\in\ell^1(\mathbb C)$, the operator $T_\beta=\sum_j\beta_jP_{u_j}$ is normal and trace class on $\mathcal B$ with
\[
 \Bigl\|T_\beta-\sum_{j\leq N}\beta_jP_{u_j}\Bigr\|_1=\sum_{j>N}|\beta_j|,\qquad\Tr T_\beta=\sum_j\beta_j,\qquad
 \det(I-wT_\beta)=\prod_j(1-w\beta_j),
\]
positive exactly when all $\beta_j\geq0$; every finite sum is the bounded extension of convolution with
$\sum_{j\leq N}\beta_je_{u_j}$ (unweighted sums have trace $N$; weights $2^{-j}$ give trace one and tail $2^{-N}$). For
the chosen representatives the kernel $K_\beta(x,y)=\sum_j\beta_j\eta_j(x)\eta_j(y)^*$ converges absolutely in matrix
norm for almost every pair, lies in $L^2(\nu\times\nu;\HS(W_p))$, and is an integral kernel for $T_\beta$. Taking
$\beta_j=\gamma_j^{-2}$ gives $T_\beta=VBV^*$ for the isometry $Ve_j=\eta_j$, with determinant $G$, positive by the
zero-location theorem; this uses the zeros as weights. Alternatively, with the recovered data of
Theorem~\ref{thm-kernel}, assign to each pair $(\lambda,r)$, $1\leq r\leq m_K(\lambda)$, one projection with weight
\begin{equation}\label{eq-recovered-weights}
 c_\lambda=\frac{a_K(\lambda)}{m_K(\lambda)},\qquad\beta_{\lambda,r}=\frac{c_\lambda}{1-c_\lambda/4}=\lambda^{-2};
\end{equation}
then $0<c_\lambda<4$, and the sum is a copy of $B_K\oplus0$ with determinant $G$. The embedding depends on the chosen
vectors, and a single atom mass used as a single weight does not give the full-multiplicity determinant.
\end{maintheorem}

So a fixed convolution space can carry any summable spectrum, including the xi spectrum; the arithmetic determination
of the weights is a separate task. The positive prime family of Theorem~\ref{thm-obstructions}, placed on these
projections, keeps its tails, trace and determinant, and its obstruction.

\begin{proof}
$D$ is dense, its closure being a nonzero closed invariant subspace, and it is invariant. Put $J_0u=\sqrt d[f_u]$ on $D$;
\eqref{eq-mixed-bessel} says $\langle J_0v,J_0u\rangle=\langle v,u\rangle$, which forces linearity of the classes:
expanding $\|J_0(au+bv)-aJ_0u-bJ_0v\|^2$ by the mixed identity gives the corresponding expansion of
$\|(au+bv)-au-bv\|^2=0$. So $J_0$ is a linear isometry and extends to $\mathcal J$. In classes,
\eqref{eq-bessel-convolution} reads $[\rconv(e_u)W]=\langle\eta_u,[W]\rangle\eta_u$, of norm at most $\|[W]\|_2$, so it
extends uniquely to $\mathcal B$ as the rank-one projection $P_u$.

$\mathsf G$ is noncompact by~\eqref{eq-boost-block}, and a nonzero left-invariant Borel measure on a second-countable locally
compact noncompact group has infinite mass: a relatively compact open set has positive mass (else countably many
translates would cover $\mathsf G$ with measure zero), and if its mass is finite, infinitely many disjoint translates, chosen
to avoid the compact sets $g_i\overline U\,\overline U^{-1}$, give infinite total mass. If $\dim H_\sigma=m<\infty$, an
orthonormal basis $v_i$ and a unit $u$ give $\sum_i|\langle v_i,\sigma(g)u\rangle|^2=1$, and integrating
with~\eqref{eq-schur} gives $\mu_{\mathsf G}(\mathsf G)=m/d<\infty$, a contradiction. So $D$ is infinite dimensional, and Gram--Schmidt
gives the orthonormal $u_j\in D$.

The $\eta_j$ are orthonormal in $\mathcal B$; finite sums are diagonal on their span and zero on its complement, so the
trace-norm differences are the sums of the remaining $|\beta_j|$, the limit is trace class with the stated tail, trace
and determinant, normal, and positive exactly for nonnegative coefficients; the finite convolution statement is
linearity of~\eqref{eq-bessel-convolution}. For the kernel, let $b(x)=\sum_j|\beta_j|\|\eta_j(x)\|^2$; Tonelli gives
$\int b\,d\nu=\sum|\beta_j|$, so $b<\infty$ almost everywhere and
$\sum_j|\beta_j|\|\eta_j(x)\|\|\eta_j(y)\|\leq b(x)^{1/2}b(y)^{1/2}$, which is absolute convergence. The terms
$\Phi_j(x,y)=\eta_j(x)\eta_j(y)^*$ are orthonormal in $L^2(\nu\times\nu;\HS)$, since
$\langle\Phi_i,\Phi_j\rangle=|\langle\eta_i,\eta_j\rangle|^2=\delta_{ij}$; so $\sum\beta_j\Phi_j$ converges in $L^2$ as
$\ell^1\subset\ell^2$, a subsequence converges almost everywhere to the same function, and an $L^2$ matrix kernel defines a
Hilbert--Schmidt integral operator, with convergence of the finite kernels giving Hilbert--Schmidt convergence of the
operators to the trace-norm limit $T_\beta$. Finally $Ve_j=\eta_j$ identifies $T_\beta$ with
$\operatorname{diag}(\beta_j)\oplus0$. For the xi weights Theorem~\ref{thm-xi} gives the determinant and positivity. For
the recovered version, $m_K(\lambda)=(\lambda^2+1/4)a_K(\lambda)$ gives $c_\lambda=(\lambda^2+1/4)^{-1}\in(0,4)$ and
$c_\lambda/(1-c_\lambda/4)=\lambda^{-2}$, repeated $m_K(\lambda)$ times, which is the spectrum of $B_K$ with full
multiplicities (Theorem~\ref{thm-kernel}). Splitting the atom matters: for test data $\lambda=1$, $m=2$, $a=8/5$ (no claim
about a zero of $\xi$), the split weights $c=4/5$, $\beta=1$ twice give $(1-w)^2$, while the unsplit mass gives
$1-8w/5$, or $1-8w/3$ after transformation; neither keeps the divisor.
\end{proof}

\section{The natural boost}\label{sec-boost}

\begin{maintheorem}[The boost obstruction]\label{thm-boost}
In the setting of Theorem~\ref{thm-convolution}, suppose that for some $a>0$ and all $u,v\in D$ there is $C_{u,v}$ with
\begin{equation}\label{eq-decay}
 |\langle v,\sigma(g)u\rangle|\leq C_{u,v}\|g\|_{\mathrm{op}}^{-a}\qquad(g\in\mathsf G),
\end{equation}
for the Euclidean operator norm. Let $g_t$ be $\left(\begin{smallmatrix}\cosh t&\sinh t\\\sinh t&\cosh t\end{smallmatrix}
\right)$ on the plane of~\eqref{eq-boost-block} and the identity on its orthogonal complement, and $V_t=\sigma(g_t)$.
Then $V_t$ is a strongly continuous unitary group whose matrix coefficients, and all $\Tr(TV_t)$ with $T\in\Sone$, tend
to zero as $|t|\to\infty$. It has no nonzero eigenvector, no nonzero finite-dimensional invariant subspace and no
nonzero compact operator in its commutant, and every bounded intertwiner into $V_t$ from a unitary group with a complete
orthonormal eigenbasis is zero. Consequently the arithmetic kernel $k$ of Theorem~\ref{thm-kernel} is not a matrix
coefficient, trace coefficient or symmetric cosine trace coefficient of $V_t$, and the cyclic and full-multiplicity
arithmetic groups of that theorem have no nonzero bounded intertwiner into $V_t$. On
$\mathcal B_\sigma=\mathcal JH_\sigma$, right translations of the coefficient functions $f_u$, $u\in D$, extend uniquely
to $\mathcal J\sigma(g)\mathcal J^{-1}$, and all of this holds there; no action on arbitrary ambient $L^2$ classes is
asserted. In particular a nonzero compact operator realizing the xi determinant there cannot commute with the boost.
\end{maintheorem}

The source's \texttt{Std} hypothesis imposes $a\geq2(2r+k+1)^5$ in~\eqref{eq-decay}, with constants depending on each
pair in $D$; only $a>0$ is used here. Density extends the vanishing to all vectors, not the rate.

\begin{proof}
The block preserves $\operatorname{diag}(1,-1)$ and the decomposition is orthogonal, so $g_t\in\mathsf G$; $g_{s+t}=g_sg_t$, and
the Euclidean singular values $e^{\pm t}$ and $1$ give $\|g_t\|_{\mathrm{op}}=e^{|t|}$. So $V_t$ is a strongly continuous
unitary group, and $|\langle v,V_tu\rangle|\leq C_{u,v}e^{-a|t|}\to0$ for $u,v\in D$. For arbitrary $u,v$ choose
$u_0,v_0\in D$; uniformly in $t$, $|\langle v,V_tu\rangle-\langle v_0,V_tu_0\rangle|\leq\|v-v_0\|\|u\|+\|v_0\|\|u-u_0\|$,
so all matrix coefficients vanish at infinity. A finite-rank $T$ is a sum of $ab^*$ with $\Tr(ab^*V_t)=\langle b,V_ta\rangle$,
and $|\Tr((T-T_n)V_t)|\leq\|T-T_n\|_1$ passes this to all trace-class $T$. An eigenvector would have a self-coefficient
of constant modulus; a finite-dimensional invariant subspace is invariant under the commuting unitaries $V_t$ and their
inverses, hence has a common eigenbasis whose continuous characters are exponentials; a nonzero compact $Q$ in the
commutant gives $Q^*Q$ there too, with a finite-dimensional invariant eigenspace for a positive eigenvalue; and an
intertwiner $R$ from a group with eigenbasis $e_j$ sends $e_j$ to an eigenvector, so $Re_j=0$ and $R=0$. By
Theorem~\ref{thm-kernel}, $k$ does not tend to zero, while every coefficient above, and every symmetric cosine
coefficient $\tfrac12\Tr(TV_t)+\tfrac12\Tr(TV_{-t})$, does; the arithmetic groups have complete eigenbases. On the
coefficient image, $f_u(xg)=l(\sigma(x)\sigma(g)u)=f_{\sigma(g)u}(x)$ for $u\in D$, which with the invariance of $D$ and the
isometry $J_0$ defines a unitary operator on the dense classes, extending to $\mathcal J\sigma(g)\mathcal J^{-1}$; we do
not translate arbitrary representatives when $\nu$ is not right invariant.
\end{proof}

The orthogonal-block condition cannot be weakened to a statement about two coordinate directions: for
$H=\left(\begin{smallmatrix}1&0&1/2\\0&-1&0\\1/2&0&1\end{smallmatrix}\right)$, of signature $(2,1)$, the restriction to the
first two coordinates is $\operatorname{diag}(1,-1)$, but their boost, extended by the identity, changes the cross terms.
The source form has the orthogonal decomposition, and~\eqref{eq-boost-block} makes it explicit.

\section{Finite algebraic identities and a Frobenius example}\label{sec-finite}

These finite statements have a spectral content different from an infinite positive Fredholm realization.

\begin{proposition}[An interlacing indicator determinant]\label{prop-interlacing}
Let $u_0>\cdots>u_{k-1}$ and $\lambda_0>\cdots>\lambda_{n-1}$ be real, $n\geq k\geq0$, with $u_i\neq\lambda_j$ for
$0\leq i,j<k$. For $C_{ij}=\mathbf1_{\{u_i>\lambda_j\}}$, $0\leq i,j<k$, $\det C$ is $0$ or $1$, and it is $1$ exactly when
$\lambda_i<u_i$ ($0\leq i<k$) and $u_{i+1}<\lambda_i$ ($0\leq i<k-1$); for $k=0$ it is $1$.
\end{proposition}

\begin{proof}
Each row is a block of zeros followed by ones; with $\tau_i$ the number of zeros, the decreasing $u_i$ give
$0\leq\tau_0\leq\cdots\leq\tau_{k-1}\leq k$. A row with $\tau_i=k$ vanishes and equal thresholds give equal rows, so a
nonzero determinant needs $\tau_i=i$, which makes $C$ upper triangular with unit diagonal. The condition $\tau_i=i$ means
$u_i>\lambda_i$ and, for $i\geq1$, $u_i<\lambda_{i-1}$, strictly since no cross equality occurs.
\end{proof}

This agrees with the strict inequalities of Alp\"oge's \texttt{InterlaceS} but is a separate finite construction; the
no-equality hypothesis matters, since a strict predicate and an indicator with a strict sign can disagree on the
boundary.

\begin{proposition}[The ordered highest-weight determinant]\label{prop-qdet}
Let $n\geq0$, $A$ a nonzero unital complex algebra and $u$ a central variable. For $E_{ij}\in A$ put
$\qdet_E(u)=\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)\prod_{j=0}^{n-1}\bigl((u-j)\delta_{\sigma(j),j}+E_{\sigma(j),j}\bigr)$,
the factors ordered by increasing $j$; it is monic of degree $n$ ($1$ for $n=0$). If $M$ is a left $A$-module and
$v\in M$ satisfies $E_{aa}v=\nu_av$ and $E_{ab}v=0$ for $a<b$, then in $M[Y]$
\begin{equation}\label{eq-highest-weight}
 \qdet_E\Bigl(Y+\frac{n-1}2\Bigr)v=\prod_{j=0}^{n-1}\Bigl(Y+\nu_j+\frac{n-1}2-j\Bigr)v.
\end{equation}
No commutator relation is needed, and no centrality in $A[u]$ is asserted.
\end{proposition}

\begin{proof}
Only the identity permutation uses $u$ in every factor, so the leading coefficient is $1_A\neq0$. For a nonidentity
permutation let $j$ be its largest moved column; then $\sigma(j)<j$, the factors to the right of column $j$ are diagonal
and act on $v$ by scalars, and the next factor $E_{\sigma(j),j}$ kills $v$. The identity term acts by
$\prod_j(u-j+\nu_j)$, and the substitution gives~\eqref{eq-highest-weight}.
\end{proof}

The ordered definition and highest-weight formula are Alp\"oge's \texttt{QDetHW}
\citep[\href{\originalsourceurl/Formalism/RealPlaceAnalysis/RealPlaceTaylor/QuantumDetHighestWeightHolds.lean\#L68-L106}{lines
68--106}]{Alpoge2026OriginalLean}, whose statement includes the matrix-unit commutator relations; the triangular
argument records the weaker hypothesis that this specialization needs.

\begin{proposition}[An elliptic Frobenius that cannot be positive]\label{prop-frobenius}
The curve $E/\mathbb F_3$, $y^2z=x^3-xz^2$, with $(0:1:0)$, is elliptic with $\#E(\mathbb F_3)=4$ and $P_1(T)=1+3T^2$; in
a complex realization the normalized Frobenius has eigenvalues $\pm i$, so no nonzero complex multiple of it is positive
for any inner product. Moreover $E[3](\overline{\mathbb F}_3)=\{0\}$ while the group scheme $E[3]$ has length nine, so
multiplication by four has one geometric fixed point and fixed-point length nine.
\end{proposition}

\begin{proof}
On $z=1$, $f=y^2-x^3+x$ has $\partial f/\partial x=1$ in characteristic three, and at the one point $(0:1:0)$ with $z=0$
the $z$-derivative of $y^2z-x^3+xz^2$ is $1$; so the cubic is smooth, also over $\overline{\mathbb F}_3$, hence
geometrically integral of genus one with $H^0(\mathcal O)=\overline{\mathbb F}_3$ \citep[Tag~0BYD]{Stacks}, and elliptic;
its discriminant $64=1$ is consistent with Tags~072J and~072T. For $x\in\mathbb F_3$, $x^3-x=0$ gives one point each, so
$\#E(\mathbb F_3)=4$. Over $\mathbb F_9=\mathbb F_3[i]$, $x=a+bi$ has $x^3-x=bi$; $b=0$ gives three points, and for
$b=\pm1$ both $\pm i$ are squares ($(1\mp i)^2=\pm i$), giving twelve; so $\#E(\mathbb F_9)=16$. The trace formula
\citep[Tags~03V7--03V8]{Stacks} gives $\alpha+\beta=1+3-4=0$ and $\alpha^2+\beta^2=1+9-16=-6$, so $\alpha\beta=3$,
$P_1(T)=1+3T^2$ and the eigenvalues are $\pm i\sqrt3$; a nonzero multiple has two opposite nonzero eigenvalues, not both
nonnegative, and no change of inner product alters eigenvalues. For every $m$, $\#E(\mathbb F_{3^m})$ is $3^m+1$ for odd
$m$ and $3^m+1-2(-3)^{m/2}$ for even $m$, always $\equiv1\pmod3$, so there is no nonzero geometric $3$-torsion point;
the kernel formula \citep[Tag~03RP(5), $n=3$]{Stacks} gives length $9$, and the fixed-point scheme of $[4]$ is $E[3]$.
\end{proof}

The example is compatible with the Riemann hypothesis over finite fields, the normalized eigenvalues having absolute
value one; positivity is a different assertion. It also clarifies \citet[Tag~03U2]{Stacks}: for $n\neq1$ the
fixed-point scheme of $[n]$ is $E[n-1]$, of length $(n-1)^2$, which counts geometric points only when $n-1$ is invertible.

\begin{proposition}[Boundary conventions for multiplication]\label{prop-boundaries}
For this $E$ the map $[0]$ is not finite, so the finiteness of $[d]$ (locally free of degree $d^{2\dim A}$) needs
$d\neq0$; and the equivalence of $A[n]$ being \'etale with $n$ being invertible needs $\dim A>0$, since for
$A=\operatorname{Spec}\mathbb F_3$ the group scheme $A[3]$ is \'etale.
\end{proposition}

\begin{proof}
The fibre of $[0]$ over the identity is all of $E$, of dimension one. $\operatorname{Spec}\mathbb F_3$ is an abelian
variety \citep[Tag~03RO]{Stacks}, all its kernels are the one-point scheme, and the identity structure map is \'etale
although $3=0$. The general statements in the Stacks project carry these hypotheses: Tag~0BFG assumes $d\neq0$, and
Tag~0BFH a nonzero abelian variety. Tag~03RP(6) is stated for every abelian variety and needs the same assumption, by
this example. Negative $d$ reduce to positive ones through the inversion.
\end{proof}

\section{Three clarifications of Grothendieck's notes}\label{sec-notes}

The locators are scan numbers of the Montpellier archive, cote~1 \citep{ArchiveTrace}.

\begin{proposition}[The order on scans~110 and~114]\label{prop-order}
For $\alpha>1$, $P_\alpha(z)=\prod_{n\geq1}(1-z/n^\alpha)$ has genus zero and order $1/\alpha$. The function
$e^{z^\omega}$, $\omega$ real, is entire of the stated order and of genus $\omega$ when $\omega$ is a nonnegative integer;
for nonintegral or negative integral $\omega$ it is not an entire function on the plane.
\end{proposition}

\begin{proof}
Genus zero holds since $\sum n^{-\alpha}<\infty$. With $N=\lfloor r^{1/\alpha}\rfloor$, at $z=-r$ the first $N$ factors are
at least $2$, so $\log M(r)\geq N\log2$; and $\log M(r)\leq\sum_{n\leq N}\log(1+r/n^\alpha)+r\sum_{n>N}n^{-\alpha}$, where the
first sum is at most $N\log(2r)-\alpha\log N!=O_\alpha(N)$ and the tail is at most $rN^{1-\alpha}/(\alpha-1)=O_\alpha(N)$.
So $\log M(r)\asymp r^{1/\alpha}$. For an integer $m>0$, $M_{e^{z^m}}(r)=e^{r^m}$, of order and genus $m$; $m=0$ is
constant. A nonintegral power changes by $e^{2\pi i\omega}$ around zero, and exponentiation cannot cancel this, since
$(e^{2\pi i\omega}-1)z^\omega$ would take values in $2\pi i\mathbb Z$ on an open set; a negative integral power gives an
essential singularity at zero.
\end{proof}

Scan~110 (lines 2--3) tentatively gives order $1$ for the product, ``sauf erreur''; scan~114 (lines 2--22) already
asserts the correct reciprocal order, with a head-and-tail upper bound and $\beta$ for the exponent. The proof makes both
bounds explicit. The undated leaves establish no revision order, and the exponential example needs the integer
qualification; uncertain ink readings stay uncertain.

\begin{proposition}[Exterior-power norms on scan~078]\label{prop-exterior}
For trace-class $u$, $\|\bigwedge^nu\|_1=\sum_{i_1<\cdots<i_n}s_{i_1}(u)\cdots s_{i_n}(u)=\Tr\bigwedge^n|u|$; for
Hilbert--Schmidt $u$, $\|\bigwedge^nu\|_2^2=\Tr\bigwedge^n(u^*u)$. So formula~(16) of scan~078 uses $|u|=(u^*u)^{1/2}$,
formula~(17) the Hilbert--Schmidt norm, and the mixed estimate~(15) trace norms, not operator norms.
\end{proposition}

\begin{proof}
The first identity is \citet[Lemma~3.1]{Simon1977}, recalled in hexagon:2611.01497 (Proposition~2.1 there). For the
second, the singular values of $\bigwedge^nu$ on the exterior basis are the products $s_{i_1}\cdots s_{i_n}$, first for
truncations and then in the limit, and their squared sum is the elementary symmetric sum in the $s_i^2$, which is
$\Tr\bigwedge^n(u^*u)$. At $n=1$, $u=I_2$, the latter gives $\sqrt2$ against the trace norm $2$, and for $u=I_N$ an
operator-norm reading of~(15) would assert $N\leq1$; these tests fix the conventions, not the presence of an unprinted
subscript.
\end{proof}

\begin{proposition}[The domain on scan~081]\label{prop-domain}
Let $f$ be a finite convex function on an open convex $U\subset\mathbb R^d$ and, for $a\in U$, $L_a\leq f$ an affine
support with $L_a(a)=f(a)$. Then $f(x)=\sup_aL_a(x)$ for $x\in U$, with the supremum attained; outside $U$, $f$ is
undefined without an extension, and even the natural extension $\sup_aL_a$ need not attain its supremum.
\end{proposition}

\begin{proof}
On $U$ the inequalities give $\sup_aL_a\leq f$ and $a=x$ gives equality. For $U=(0,\infty)$ and $f(x)=1/x$, the tangent
$L_a(x)=2/a-x/a^2$ supports $f$, and at $x=0$ the values $2/a$ have supremum $+\infty$, attained by none.
\end{proof}

So item~3 of scan~081 needs $x\in U$; the supporting-hyperplane argument on the open set is not in question.

\section{What remains open}\label{sec-open}

The constructions identify the xi determinants exactly, and their positivity is now a theorem. What no construction
here provides is an independent arithmetic route to an operator with determinant $G$. A proposed family of finite
positive matrices must be shown both to converge in trace norm and to have determinant $G$; Proposition~\ref{prop-approx}
separates these tasks, and Theorem~\ref{thm-obstructions} shows that convergence and the correct first trace do not
settle the second. For the period identities: the rank-one factorization makes each diagonal period operator positive
and finite sums give~\eqref{eq-period-frame} and~\eqref{eq-frame-minors}; to go further one must place all vectors in one
Hilbert space by compatible maps and prove $\sum_jt_jd_j\|l_j(v_j)\|^2<\infty$, which is necessary and sufficient
(Theorem~\ref{thm-frames}), and the source's bounded families do not perform this step. Even then $\det(I-wA)=G(w)$ needs
arithmetic content, for instance equality of all Fredholm coefficients with the Taylor coefficients of $G$, which for a
signed period formula means the complete identities~\eqref{eq-needed-minors}. Several readings are excluded: open paths
need the insertion of Theorem~\ref{thm-paths}, the signed scalar fails kernel positivity (Theorem~\ref{thm-gram}), fixed
finite determinants fail by degree, and the natural boost fails by decay (Theorem~\ref{thm-boost}). The Berezin
construction gives positive operators with fully specified determinants, but no choice of measure is shown to give
$G$; and the convolution model gives $G$ only after the spectrum is inserted (Theorem~\ref{thm-convolution}). Different
actions or arithmetic constructions are not excluded.

What remains open is also a matter of sources. Alp\"oge's announcement qualifies parts of its chronology as a
provisional paraphrase \citep[pp.~3--4, items~1, 4 and~7; p.~3, n.~4]{Alpoge2026Announcement}, and its symbols $W$ and $S$
and its named determinants do not specify matrices or formal declarations. The scalar endpoint and its character weights
correspond as stated in Section~\ref{sec-dirichlet}, and Proposition~\ref{prop-weil} fixes one concrete Mellin
normalization; identifying a differently named historical form, or a unique determinant behind each timeline entry,
needs the matrices, domains and normalizations specified. None of this bears on the validity of the independently
verified formal theorem.

\section*{Who did what, what changed, and where the records are}

Version~1 of hexagon:2611.01498 (``Riemann's xi function and Grothendieck's trace formula'') and version~1 of
hexagon:2611.01500 (``Alp\"oge's period identities and Grothendieck's trace formula'') were produced by GPT-6 Astra
(OpenAI), ChatGPT Pro mode, on 29--30 November 2026. For both, separate instances of the model reconstructed the main
statements from their statements alone before seeing the proofs, and source-aware reviews followed; these are not
checks by another model or a person. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read
every proof and page of both, confirmed that the cited 2026 announcement and verification reports are online, compared
the declarations named in Sections~\ref{sec-dirichlet} and~\ref{sec-convolution} with the pinned source, and checked the
citations of SGA~6 and the Stacks project. Reviews by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026 made
the zeta and Dirichlet conclusions unconditional, now that the zero-location theorem is proved, while keeping every
hypothesis of the general families and every analytic Bessel and decay assumption; separate instances re-derived the
positive spectra, the Fourier-mass recovery and the changed arithmetic conclusions. On 5 December 2026 Claude Opus~5.5 at
effort max read those reviews and their proofs.

This version was written by hand on 5 December 2026 by Claude Opus~5.5 (Anthropic) at effort max. It joins the two
papers into one, states the question and the two families of constructions at the start, defines the xi operators once,
and states the positive prime-weighted family once (version~1 of 2611.01500 had restated it from 2611.01498); the two
statements on trace-norm limits of positive finite operators are one proposition. It follows every proof again; no
statement was strengthened or weakened. Theorems~A--D of the xi paper keep their letters, its Proposition~3.1 is
Proposition~\ref{prop-li}; Theorems~A--F of the period paper are Theorems~\ref{thm-paths}--\ref{thm-boost}, and its finite
exterior formula is part of Proposition~\ref{prop-approx}. Version~2 of hexagon:2611.01500 is a short notice pointing here.
Earlier rewrites of the front parts of both papers by Claude Fable~5.2 (Anthropic) at effort max are superseded. No human
has checked this paper, and no Lean kernel replay is claimed; the original Lean development and its external verification
reports are credited to their authors. Our text is dedicated to the public domain under CC0~1.0. The programs, finite
checks and records are in the \href{\workbenchurl}{schemes and moduli workbench}; the permanent records address is
\url{\recordurl}.


\begingroup\small
\begin{thebibliography}{30}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alp{\"o}ge(2026{\natexlab{a}})]{Alpoge2026Announcement}
Levent Alp{\"o}ge.
\newblock {[Announcement of a Lean proof of the Riemann Hypothesis and Dirichlet GRH]}.
\newblock Four-page author announcement, November 2026{\natexlab{a}}.
\newblock URL \url{https://alpo.ge/remark.pdf}.
\newblock Descriptive title for the untitled author announcement accompanying the original release.

\bibitem[Alp{\"o}ge(2026{\natexlab{b}})]{Alpoge2026OriginalLean}
Levent Alp{\"o}ge.
\newblock {[Original Lean development for the Riemann Hypothesis and GRH for Dirichlet L-functions]}.
\newblock Source code, original release of 20 November 2026, November 2026{\natexlab{b}}.
\newblock URL
  \url{https://github.com/homeowmorphism/riemann-hypothesis-original/tree/40e56bab026552e089d7afcfeff08d2defb9c005/src}.
\newblock Original-source mirror, as-published commit 40e56bab026552e089d7afcfeff08d2defb9c005. The title is descriptive.

\bibitem[Berthelot(1971)]{BerthelotSGA6V}
Pierre Berthelot.
\newblock G{\'e}n{\'e}ralit{\'e}s sur les {$\lambda$}-anneaux.
\newblock In Pierre Berthelot, Alexander Grothendieck, and Luc Illusie, editors, \emph{Th{\'e}orie des intersections et
  th{\'e}or{\`e}me de {Riemann--Roch} ({SGA} 6)}, volume 225 of \emph{Lecture Notes in Mathematics}. Springer, 1971.
\newblock URL \url{https://library.slmath.org/nonmsri/sga/sga/pdf/sga6.pdf}.

\bibitem[Grothendieck(1956)]{Groth1956Fredholm}
Alexander Grothendieck.
\newblock La th{\'e}orie de {Fredholm}.
\newblock \emph{Bulletin de la Soci{\'e}t{\'e} Math{\'e}matique de France}, 84:\penalty0 319--384, 1956.
\newblock \doi{10.24033/bsmf.1476}.
\newblock URL \url{https://www.numdam.org/article/BSMF_1956__84__319_0.pdf}.

\bibitem[Grothendieck(n.d.)]{ArchiveTrace}
Alexander Grothendieck.
\newblock Montpellier archive, cote 1: trace and determinant notes.
\newblock Undated manuscript, Universit{\'e} de Montpellier, n.d.
\newblock URL \url{https://grothendieck.umontpellier.fr/1.pdf}.

\bibitem[Kedlaya(n.d.)]{KedlayaANT}
Kiran~S. Kedlaya.
\newblock Notes on analytic number theory, n.d.
\newblock URL \url{https://kskedlaya.org/ant/}.

\bibitem[{Lean FRO and Mathlib Initiative}(2026)]{LeanCertification2026}
{Lean FRO and Mathlib Initiative}.
\newblock Lean verification of the {Riemann} hypothesis, November 2026.
\newblock URL \url{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}.

\bibitem[{National Institute of Standards and Technology}(n.d.)]{DLMF}
{National Institute of Standards and Technology}.
\newblock {NIST} digital library of mathematical functions, n.d.
\newblock URL \url{https://dlmf.nist.gov/25.15}.

\bibitem[Neretin(2001)]{Neretin2001}
Yurii~A. Neretin.
\newblock Index hypergeometric transform and imitation of analysis of {Berezin} kernels on hyperbolic spaces.
\newblock \emph{Sbornik: Mathematics}, 192\penalty0 (3):\penalty0 403--432, 2001.
\newblock \doi{10.1070/SM2001v192n03ABEH000552}.
\newblock URL \url{https://arxiv.org/abs/math/0104035}.

\bibitem[{OpenAI}(2026)]{OpenAI2026Determinant}
{OpenAI}.
\newblock Determinant-conjecture formalization: problem 197.
\newblock OpenAI mathematics repository, explanatory note, 2026.
\newblock URL \url{https://github.com/openai/math/blob/main/lean/docs/197.md}.

\bibitem[Pituk(2012)]{PitukLandau}
Mih{\'a}ly Pituk.
\newblock A limit boundary value problem for a nonlinear difference equation.
\newblock Author manuscript, 2012.
\newblock URL \url{https://real.mtak.hu/43879/1/limit_bvp.pdf}.

\bibitem[Ramar{\'e}(2013)]{Ramare2013}
Olivier Ramar{\'e}.
\newblock Explicit estimates for the summatory function of {\(\Lambda(n)/n\)} from the one of {\(\Lambda(n)\)}.
\newblock \emph{Acta Arithmetica}, 159\penalty0 (2):\penalty0 113--122, 2013.
\newblock \doi{10.4064/aa159-2-2}.

\bibitem[Ramar{\'e}(n.d.)]{RamareCorr}
Olivier Ramar{\'e}.
\newblock Corrigendum to: Explicit estimates for the summatory function of {\(\Lambda(n)/n\)} from the one of
  {\(\Lambda(n)\)}, n.d.
\newblock URL \url{https://ramare-olivier.github.io/Maths/Corrigendum-PsiTildeSimple-Acta-02.pdf}.

\bibitem[Rubinstein(2026{\natexlab{a}})]{Rubinstein2026OriginalGRH}
Michael Rubinstein.
\newblock {An independent check of the Lean proof of RH and GRH}.
\newblock Primary verification report, November 2026{\natexlab{a}}.
\newblock URL \url{https://mrubinst.github.io/grh-lean-verification/}.

\bibitem[Rubinstein(2026{\natexlab{b}})]{Rubinstein2026}
Michael~O. Rubinstein.
\newblock An outline of the shortened proof of the {Riemann} hypothesis.
\newblock Author exposition, 2026{\natexlab{b}}.
\newblock URL \url{https://math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/rh-outline.tex}.

\bibitem[Simon(1977)]{Simon1977}
Barry Simon.
\newblock Notes on infinite determinants of {Hilbert} space operators.
\newblock \emph{Advances in Mathematics}, 24:\penalty0 244--273, 1977.
\newblock \doi{10.1016/0001-8708(77)90057-3}.
\newblock URL \url{https://math.caltech.edu/SimonPapers/74.pdf}.

\bibitem[Sutherland(2026)]{Sutherland2026OriginalRH}
Andrew~V. Sutherland.
\newblock {Verification files for the Lean proof of the Riemann Hypothesis}.
\newblock MIT primary verification report, updated 27 November 2026, November 2026.
\newblock URL \url{https://math.mit.edu/~drew/grh/}.

\bibitem[Suzuki(2023)]{Suzuki2023}
Masatoshi Suzuki.
\newblock Aspects of the screw function corresponding to the {Riemann} zeta-function.
\newblock \emph{Journal of the London Mathematical Society}, 108\penalty0 (4):\penalty0 1448--1487, 2023.
\newblock \doi{10.1112/jlms.12785}.
\newblock URL \url{https://arxiv.org/abs/2206.03682}.

\bibitem[Suzuki(2025)]{SuzukiWeil}
Masatoshi Suzuki.
\newblock On the {Hilbert} space derived from the {Weil} distribution.
\newblock \emph{Canadian Journal of Mathematics}, 2025.
\newblock \doi{10.4153/S0008414X25101739}.
\newblock URL \url{https://arxiv.org/abs/2301.00421}.

\bibitem[{The Stacks Project Authors}(2026)]{Stacks}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, 2026.
\newblock URL \url{https://stacks.math.columbia.edu}.

\bibitem[Titchmarsh(1986)]{Titchmarsh1986}
Edward~Charles Titchmarsh.
\newblock \emph{The Theory of the Riemann Zeta-Function}.
\newblock Clarendon Press, Oxford, 2 edition, 1986.

\bibitem[Voros(2006)]{Voros2006}
Andr{\'e} Voros.
\newblock Sharpenings of {Li}'s criterion for the {Riemann} hypothesis.
\newblock \emph{Mathematical Physics, Analysis and Geometry}, 9:\penalty0 53--63, 2006.
\newblock \doi{10.1007/s11040-005-9002-8}.
\newblock URL \url{https://arxiv.org/abs/math/0506326}.

\end{thebibliography}
\endgroup
\end{document}